\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[protrusion=true,expansion=false]{microtype}
\definecolor{ink}{HTML}{15324B}
\definecolor{link}{HTML}{145D68}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
 pdftitle={Cubic Bit Complexity for the Ordinary Eigenspaces of Integer Matrices},
 pdfauthor={Jianwei Li},bookmarksnumbered=true]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\soft}{\widetilde O}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\htb}{\operatorname{ht}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\MM}{\mathsf{MM}}

\newcommand{\Zii}{\mathbb Z[\mathrm i]}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\RR}{\mathcal R}

\newcommand{\vv}{\widehat V}
\newcommand{\uu}{\widehat U}
\newcommand{\matAhat}{\widehat A}

\newcommand{\KL}{\mathcal K}
\newcommand{\Obs}{\mathcal O}
\newcommand{\Hk}{\mathcal H}

\newcommand{\Ht}{\operatorname{ht}}
\newcommand{\Log}{\log^{+}}
\begin{document}
\thispagestyle{plain}\enlargethispage{9pt}
\begin{center}\setlength{\parskip}{0pt}
{\LARGE\bfseries\color{ink}Cubic Bit Complexity for the Ordinary\\[4pt] Eigenspaces of Integer Matrices\par}
\vspace{7pt}
{\large Jianwei Li\par}
{\small\href{mailto:lijianweithu@gmail.com}{\texttt{lijianweithu@gmail.com}}\par}
\vspace{2pt}
{\small 28 December 2026\par}
\end{center}
\begin{abstract}
Let $A$ be an $n\times n$ integer matrix and let $B=\lceil\log_2(2n(1+\|A\|_{\max}))\rceil$.
We give a deterministic algorithm that computes the characteristic polynomial,
the algebraic and geometric multiplicities of each eigenvalue, and integral
polynomial bases for all ordinary right eigenspaces in $\widetilde O(n^3B)$ bit
operations. It also approximates the eigenvalues and the individually
normalized basis vectors to absolute error $2^{-p}$ in $\widetilde O(n^3B+n^2p)$
bit operations in total. The precision is unrestricted and the matrix may
be defective. Computing the eigenvalues alone costs $\widetilde O(n^3B+np)$ bit operations.

For integral coefficients written explicitly in the power basis, the cubic
bound is \emph{worst-case optimal up to polylogarithmic factors}, even for
binary matrices. The combined $\widetilde O(n^3B+n^2p)$ bound is likewise optimal
up to polylogarithmic factors when the numerical coordinates are written
with fixed-width fractional fields.

The exact algorithm replaces a large polynomial nullspace problem by a sequence
of low-rank modifications. When both the number of roots and the eigenspace
dimension are near $\sqrt n$, we control denominators and large complex values
separately and join the two computations by polynomial multipliers. A Las Vegas
variant uses random integral generators. The numerical algorithm groups close
roots by their aggregate separation costs and recovers selected vectors from
sparse observations.
\end{abstract}
\noindent{\small\textbf{Keywords.} Exact linear algebra, eigenspaces, bit complexity, Krylov matrices,
polynomial root approximation.}
\par\noindent{\small\textbf{2020 Mathematics Subject Classification.} Primary 68W30. Secondary 15A18, 65F15, 68Q25.}

\section{Introduction}\label{sec:intro}
Computing an eigenvector to a prescribed accuracy requires specifying which
exact vector is being approximated. A repeated eigenvalue need not have a
preferred basis. A defective matrix need not even have $n$ independent
eigenvectors. We ask for a basis of each kernel $\ker(\lambda I-A)$ and
a forward approximation to each of its columns after normalization. A
symbolic description fixes the answers even when rounding obscures linear
independence.

There are two obstacles to a cubic bit bound. First, computing polynomial
representatives can produce $n^2$ coefficients of order $nB$ bits. An extra
matrix multiplication on all these data can be too expensive. Second,
small values of the polynomials at particular roots can render uniform
absolute evaluation inaccurate after normalization. A single tiny eigenvalue
gap may cost quadratically many bits in the dimension even for a binary
matrix \cite{gaps}. Charging that precision to every coordinate at every
root would exceed the desired bound.

\subsection{Output and results}
Write $\chi_A(x)=\det(xI-A)$, and put
\[
 B=\lceil\log_2(2n(1+\|A\|_{\max}))\rceil,\qquad H=nB,\qquad P=H+p .
\]
Logarithms are binary unless marked otherwise. We count bit operations on
a logarithmic-word RAM. The notation $\soft$ suppresses fixed powers of
$\log(2+nBp)$. All powers of $n$ in the algorithms are fixed, and integer
dimensions are rounded as necessary. We treat bounded $n$ directly over
constant-degree extensions, or by the same formulas with direct arithmetic.

\begin{definition}[Polynomial certificate]\label{def:cert}
Partition the distinct complex roots of $\chi_A$ into groups given by pairwise
coprime, monic, square-free $q\in\Z[x]$ with $\prod q=\rad\chi_A$.
On each group the geometric multiplicity is a constant $k$. A certificate
consists of this $k$ and
\[
 W\in\Z[x]^{n\times k},\qquad D\in\Z[x],\qquad V\in\Z^{n\times k},
 \qquad \deg W,\deg D<d=\deg q,
\]
satisfying
\begin{equation}\label{eq:cert}
 (xI-A)W\equiv0,\qquad V\tr W\equiv D I_k\pmod q,\qquad \gcd(D,q)=1 .
\end{equation}
The degree of a matrix polynomial is the maximum entry degree. The
coefficients of $W,D$ are written explicitly as binary integers in the
power basis. A separate square-free decomposition of $\chi_A$ records
algebraic multiplicities.
\end{definition}
At a root $\lambda$ the second congruence proves column independence.
The algorithm proves the matching upper bound on nullity separately.
Different groups can have the same $k$. Since $\sum_q kd\le n$, there
are at most $n^2$ scalar coefficients of $W$ in all.

\begin{theorem}\label{thm:main}
Given $A\in\Z^{n\times n}$ and $p\ge1$, the following bounds hold deterministically.
\begin{enumerate}
\item The characteristic polynomial, its square-free decomposition and all
certificates of Definition~\ref{def:cert} cost $\soft(n^3B)$ bit operations.
The coefficients of $W,D$ have $O(H)$ bits and the entries of $V$ have $O(B)$ bits.
\item All distinct complex eigenvalues with their algebraic multiplicities
can be approximated to absolute error $2^{-p}$ in $\soft(n^3B+np)$ bit operations.
\item In $\soft(n^3B+n^2p)$ bit operations in total one can also return,
for every root $\lambda$ and every column $w$ of its certificate, a dyadic
vector $\widetilde w$ with
\[
 \left\|\widetilde w-\frac{w(\lambda)}{\|w(\lambda)\|_2}\right\|_2
 \le 2^{-p}.
\]
\end{enumerate}
No upper bound on $p$, separation hypothesis or restriction on the Jordan
structure is required.
\end{theorem}
The eigenvalues have exact labels from their factors and isolating disks.
Distinct labels may have the same rounded value. The bases may be poorly
conditioned. The theorem makes no assertion about the rank of the rounded
columns, an inverse change of basis, or generalized eigenvectors. Applying it
to $A\tr$ also gives left eigenspaces.

\begin{theorem}\label{thm:lower}
For every sufficiently large $n$ and every integer $m\ge1$, there is a
matrix $A\in\{0,m\}^{n\times n}$ for which every certificate family in
Definition~\ref{def:cert} requires $\Omega(n^3B)$ bits for $W$ alone.
With fixed-width $p$-bit fractional fields for the numerical coordinates,
the combined output requires $\Omega(n^3B+n^2p)$ bits on the same input.
\end{theorem}
\lead{Worst-case optimality}Theorems~\ref{thm:main} and~\ref{thm:lower}
show that the $\soft(n^3B)$ bound for exact certificates and the
$\soft(n^3B+n^2p)$ bound for the combined output are worst-case optimal
up to polylogarithmic factors. In particular, for $m=1$ the construction
in Section~\ref{sec:lower} gives a binary matrix with $B=\Theta(\log n)$.
Every admissible basis for one group of simple roots contains
$\Omega(n^2)$ integer coefficients of $\Omega(n\log n)$ bits each.
The group has $\Theta(n)$ roots, so writing the corresponding normalized
eigenvectors costs a further $\Omega(n^2p)$ bits in the prescribed format.
The cubic lower bound depends on the explicit integral power basis.
The complexity of compressed certificates and of numerical output alone
remains open.

\subsection{Related work}
Giesbrecht and Storjohann \cite{GS} developed Las Vegas algorithms for
rational forms of integer matrices, including transformations to Frobenius
form. Tajima, Ohara and Terui \cite{TOT1,TOT2} represent eigenvectors
and Jordan chains by polynomials in the eigenvalue. Their analysis in
\cite[Theorem~17]{TOT2} concerns a selected factor under two assumptions
on the chains and the availability of annihilating polynomials. The cost
there counts arithmetic operations. In particular, polynomial eigenvectors
and the divided differences used to construct them have substantial prior
history.

For an integer matrix of entry bit length $a$ and output precision $b$,
Dey, Kannan, Ryder and Srivastava \cite[Theorem~9]{DKRS} give an expected
$O^*(n^{\omega+3}a+n^4a^2+n^\omega b)$ bit bound for approximate Jordan
normal form, in their notation. Their output includes a similarity
transformation and Jordan structure. Srivastava \cite[Section~2]{Sriv}
discusses forward diagonalization with control of the inverse
transformation as well. These stronger transformation requirements
preclude a direct comparison based only on the exponents.

Banks, Garza-Vargas, Kulkarni and Srivastava \cite[Theorem~1.6 and
Corollary~1.7]{Banks} obtain fast backward diagonalization and a forward
guarantee that uses a bound on the eigenproblem condition number.
Sobczyk \cite{Sob} gives deterministic algorithms for Hermitian problems,
including bit bounds for eigenvalues. Our input class includes nonnormal
and defective matrices. To our knowledge the combination of
Definition~\ref{def:cert} and the unrestricted forward bound in
Theorem~\ref{thm:main} has not previously been established.

\subsection{Proof outline}
The following division of the problem explains the role of the
multiplicities. Here $m=\lceil n^{.30}\rceil$. In the last three rows
$K$ is the largest geometric multiplicity in a dyadic group and $g$ is
the number of distinct roots in that group.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Range & Main operation\\
\midrule
Algebraic multiplicity $\le m$ & Scaled minors of a small transfer matrix\\
Larger, $K<n^{.499}$ & Short powers on digits of leading coefficients\\
Larger, $g<n^{.499}$ & Expansion by successive Schur complements\\
Larger, $K,g\ge n^{.499}$ & Simultaneous integral and complex corrections\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{sec:tools} obtains the characteristic polynomial using
different moduli at consecutive levels of a division-free algorithm.
Section~\ref{sec:low} constructs certificates for small algebraic
multiplicities. Section~\ref{sec:high} reduces the remaining groups to
a common nonsingular matrix and settles the two unbalanced cases.
Sections~\ref{sec:balanced}--\ref{sec:recover} prove the balanced case.
The key device is a multiplier for each column. Its degree controls the
cost of recovering values at roots where the multiplier vanishes.
Appendix~\ref{sec:random} gives a shorter Las Vegas alternative for this
step using logarithmically many random generators.

Sections~\ref{sec:moments}--\ref{sec:final} give a deterministic numerical
algorithm from the certificates alone. It uses aggregated logarithmic
bounds twice, first to choose accurate scales and then to interpolate
on separated subsets of roots. The sparse observations in
Section~\ref{sec:observe} let us increase working precision while
decreasing the number of rows. Appendix~\ref{sec:roots} supplies the
root refinement used throughout.

\section{Arithmetic and characteristic polynomials}\label{sec:tools}

The bit height $\Ht$ is the maximum binary length of the entries or
coefficients, counting zero as one bit. We use the maximum absolute
coefficient norm on polynomial arrays. For complex matrices we specify
the entrywise maximum or use the Euclidean operator norm. Polynomial
factors in $n$ in a norm bound cost $O(B)$ guard bits.

\subsection{Arithmetic inputs}\label{sec:arith}
We state the quantitative dependencies explicitly. Some are recent
preprints. Throughout, $2.25<\omega<2.26$ is a fixed feasible square
matrix exponent, using \cite[Corollary~1.2]{U}. Every occurrence of
$n^{o(1)}$ in a cost estimate has a fixed power saving available to
absorb it. We use the following strict rectangular bound from
\cite[Theorem~1.3 and Section~7]{Pei}. For a fixed constant $c>0$,
\begin{equation}\label{eq:thin}
 \log_a w+\log_b w\le1-c
 \quad\Longrightarrow\quad
 \MM(a,w,b)=\soft(ab)
\end{equation}
on word inputs, where the arguments are the row count, inner dimension
and column count. The same cost holds for the permuted product
$\MM(a,b,w)$. Indeed, pair the output with a third input and transpose
the linear maps on the corresponding legs of the bilinear construction.
The explicit substitutions and coefficient extractions in
\cite[Sections~4 and 7]{Pei} allow this operation with polylogarithmic
overhead. Bounded dimensions can always be handled directly.

For $v$-bit integers the extra factor is $\soft(v+\log n)$.
In the thin construction the linear maps have common denominators and
additional bit lengths bounded by polylogarithms. In square multiplication
one can fix a finite bilinear formula with exponent strictly smaller than
$\omega$ over a fixed number field by algebraic specialization of the
coefficient identities. Recursing in a rational basis then adds $O(\log n)$
bits from the fixed coefficients and denominators. For multiplication
over a residue ring lift to integers, multiply and reduce. With polynomial
length $l$, separate signs and pack coefficients at intervals of
$O(v+\log(nl))$ bits. This adds a factor $\soft(l)$. The same argument
handles Gaussian integers and dyadics with a common denominator.
We never infer a polylogarithmic overhead from an exponent at equality
in \eqref{eq:thin}.

For an integer matrix of dimensions at most $N$ and height $u$, we use
Zhou and Wang \cite[Theorems~1.1--1.2]{ZW} for rank and a nonsingular
rank minor, determinant, Smith generators, full-column-rank row Hermite
form, and a single rational solve with right side of height $u$. Their
deterministic cost is $\soft(N^{\omega+o(1)}u)$.
We also use \cite[Lemma~4.2]{ZW} in the following form. Let $G$ be
nonsingular of order $N$, $u\ge\Ht G+\log(2N)$ and $\ell\nmid\det G$
a given prime of $O(u)$ bits. For $v\ge u$ and $b v=O(Nu)$ one may
apply $G^{-1}$ on either side to $b$ columns or rows of $O(v)$ bits
modulo an $O(v)$-bit power of $\ell$ in the same bound. This includes
preparation of the query. The smaller systems from their Schur
construction are used explicitly in Sections~\ref{sec:schur}
and~\ref{sec:project}.

We use fast integer and polynomial arithmetic, product and remainder
trees, and Hensel lifting as in \cite{MCA}. A superdiagonal companion
matrix has ones immediately above the diagonal and the negatives of
the nonleading coefficients in the last row, in ascending order. Over a
prime field a Frobenius similarity with such blocks costs
$\soft(N^\omega)$ field operations \cite[Corollary~5.2]{NPV}, using
the transpose if necessary. Blocks are in descending divisibility order.
Thus a root of nullity $k$ occurs in precisely the first $k$ blocks.
Scalar arithmetic in all the small prime fields costs polylogarithmically
many bits per operation.

\subsection{Heights, primes and polynomial operations}\label{sec:primes}
Every root of $\chi_A$ has modulus at most $2^B$. A monic divisor of
degree $d$ has height $O(dB)$. In monic division through length $l\ge d$,
the coefficients of the inverse reversed divisor are complete homogeneous
symmetric polynomials in the roots, of absolute value $2^{O(lB)}$.
Thus forming a remainder of an input of height $v$ costs
$\soft(l(v+lB))$. Reduction alone amplifies absolute errors by at most
$2^{O(lB)}$. The estimates extend to any monic polynomial whose roots
have modulus $2^{O(B)}$.

Use \cite[Theorem~1.2]{ZW} for exact rank, independent columns and a nonzero maximal minor. The signed determinant of the minor is also available. For degree $O(n)$, height $O(H)$, monic integer polynomials all needed nonzero discriminants and resultants have $O(nH)$ bits. A constant number of exclusions per stage is affordable. Sieve primes above $10n^2$ with total bit length $O(nH)$ exceeding the bad-prime bound, using a sufficiently large constant. This only requires sieving up to $O(n^2+nH)$. Reduce integers and polynomial coefficients by product trees and test coprimality over every field. The total cost is $\soft(n^2 H)$, even with $\soft(n)$ field operations per prime. Every chosen prime has $O(\log(nB))$ bits.

For clarity, an exact gcd of a monic polynomial of degree $e$ and a
second polynomial of degree $O(e)$ and height $O(H)$ here costs
$\soft(e^2H)$. The minimum modular gcd degree equals the true degree
once the tested primes have total bit length larger than the
$O(eH)$-bit cofactor resultant bound. At all primes attaining the minimum
the monic gcd is correct modulo that prime. Allow another $O(eH)$
bits of primes to ensure reconstruction by the Chinese remainder theorem
(CRT). Cofactor heights are $O(H)$ by monic division by the true gcd.
For square-free decomposition compute the radical by one such gcd,
choose a prime preserving its separability, and group the factors by
multiplicity over that field, whose characteristic exceeds the degree.
The groups lift uniquely in the radical. They are integral by conjugacy.
This procedure and any refinements by intersections of two coprime
factor lists fit $\soft(n^2H)$, by using the same good field for the
intersections and lifting the resulting partition. Even all pairwise
field gcds cost $\soft(n^2)$ in total. In a balanced lifting tree, the
degrees sum to at most $n$ at each depth.

\lead{Short powers}
With $s\le n$ and $O(n/s)$ initial columns of height $O(B)$,
all the first $O(s)$ iterates by an order-$O(n)$ matrix of height
$O(B)$ cost $\soft(n^\omega sB)$ by repeated doubling. At each doubling
the concatenated width is $O(n)$ and all entries have $O(sB)$ bits.
A polynomial of degree $O(s)$ and height $O(sB)$ can be evaluated on the
matrix at the same cost. Work over a CRT of total length $O(sB)$.
For each prime reduce the polynomial modulo the companion polynomials,
use shifts to obtain its action on each block and undo the similarity.
These arguments work whenever the required powers and products have
the stated height bounds.

\subsection{Changing the modulus in a determinant computation}\label{sec:char}

\begin{lemma}\label{lem:char}
The polynomial $\chi_A$ can be computed deterministically in $\soft(n^3B)$
bit operations. The same holds for the scaled inputs specified below.
\end{lemma}
\begin{proof}
\lead{Level-dependent modulus}Villard's algorithm \cite[Algorithms~1.1 and~4.5]{Vill} uses the cyclic shift $M e_j=e_{j+1}$ with indices modulo the padded order $N$, a power of two, and the pencil
\[
                  L(t)=(I-tA)M .
\]
At level $m=N/d$ the input consists of $2d$ projected moments $X_m\tr L(t)^jY_m$ with coordinate selectors. The transition uses a generating polynomial, truncated modulo $t^{4d}$, to extend the sequence through index $4d-1$. It passes only selected entries of the resulting moments to the next level. Those entries are exact polynomials of $t$-degree below $4d$. The internal truncated generator is discarded. The lifting step uses a permutation as its constant Hankel matrix, so the algorithm works over every commutative coefficient ring.

Use the maximum row sum of polynomial coefficient one-norms. It is submultiplicative and at most $2^{O(B)}$ for $L$. Therefore every coefficient to be passed to the next level has $O(dB)$ bits. Run this level over $\Z/2^{C dB}\Z$, for a sufficiently large fixed $C$, and center the exported entries. These are the exact integer inputs to the next level, which uses a larger modulus. At $m=1$ use $O(NB)$ bits and center the coefficients of $\det(I-tA)$, then reverse and remove the zero padding.

A level costs $\soft(m^\omega d^2)$ ring operations by \cite[Lemma~4.6 and Section~5]{Vill}. It follows that the bit cost is
\begin{equation}\label{eq:char}
 \soft\left(\sum_{d=1,2,4,\ldots,N}(N/d)^\omega d^3 B\right)
                 =\soft(n^3B).
\end{equation}
A fixed $H$-bit modulus at every level would not yield \eqref{eq:char}.

\lead{Scaled inputs}Later $A$ is replaced by $C$ of order $O(n)$ with a known diagonal scaling $S=\diag(R^{e_i})$, $\log R=O(B)$, $0\le e_i\le g$, and $\|S^{-1}CS\|\le 2^{O(B)}$. All integer exponents between zero and the maximum occur. Include padding at exponent zero, then order the coordinates by decreasing $e_i$ before applying the cyclic shift. Now $e_i-e_{i+1}\le1$ even across the wrap, so $\|S^{-1}MS\|\le R$. Conjugate the pencil and then undo the scaling to bound raw moments by $O((g+d)B)$ bits. The same computation costs $\soft((n^3+n^\omega g)B)$, cubic for $g=O(n^{.70})$.
\end{proof}
By Appendix~\ref{sec:roots}, the square-free factors can be refined
simultaneously to $C(p+nH)$ bits per root for any fixed $C$ in
$\soft(n^3B+np)$ bit operations. This proves the eigenvalue assertion
of Theorem~\ref{thm:main}. In the exact stage $p=1$ suffices for these calls.

\section{Small algebraic multiplicities}\label{sec:low}

Two different changes of basis occur in this section. The first is over a small field
and determines a useful choice of starting columns. The second is an implicit
calculation modulo a prime power. It allows a small number of products at high
precision without building a full similarity at that precision.

\subsection{A transfer calculation with arbitrary thin inputs}\label{sec:transfer}
\begin{lemma}\label{lem:transfer}
Set $m=\lceil n^{.30}\rceil$ and $s=\lceil n/m\rceil$. For any integer $C$ of order $n$ and height $O(B)$, write $D=\chi_C$. Given $O(m)$-column integer panels $U,V$ of height $O(B)$, consider the two tasks
\begin{equation}\label{eq:transfer}
 V\tr\adj(xI-C)U,\qquad
       \mathcal E_C(\Psi)=\sum_{i<n} C^i U\Psi_i
                    \pmod{\ell^b},
\end{equation}
where $\ell^b$ has $O(H)$ bits. We select the lifting prime $\ell$ as
described below, allowing the additional resultant exclusions of
Section~\ref{sec:primes}. Once the modulus is fixed, the input
$\Psi(x)=\sum_{i<n}\Psi_i x^i$ to the second task is supplied by its
coefficient residues modulo $\ell^b$. It has $O(m)$ columns and may
depend on the modulus. The first answer is exact over $\Z$. Together the
two tasks in \eqref{eq:transfer} cost $\soft(n^3B)$ bit operations.

\end{lemma}
\begin{proof}
\lead{Remove excess chains}Let $a_\lambda$ be multiplicity in $D$, form
\[
 h=\prod_\lambda(x-\lambda)^{\lfloor a_\lambda/m\rfloor},\quad
 G=h(C),\quad b_0=\rank G.
\]
This uses only square-free decomposition, and $\deg h\le s$. Evaluate $G$ by short CRT and Frobenius form as in Section~\ref{sec:primes}, in $\soft(n^\omega sB)$. Select $\ell$ preserving the rank of $G$ and square-freeness of $\rad D$. On the image of $G$ over this prime there are at most $m$ invariant factors. Indeed only chains of length strictly greater than $\lfloor a_\lambda/m\rfloor$ survive for that root. Algebraic multiplicities are preserved because distinct roots of the radical remain distinct upon reduction.

\lead{Balanced stacks}Take an image basis over the field and transform the restriction to companion blocks using \cite{NPV}. In each block split its consecutive coordinate interval into chunks of length at most $s$. In a superdiagonal companion block, a row at the left end generates the coordinate rows of a chunk under right multiplication. Use the transposed construction for input columns, using a separate similarity if needed. There are $O(m)$ chunks on either side. Lift each input start as $G$ times a small integer preimage found over the field, and lift each output row as a small representative of an ambient row. Write $L,R$ for these start columns and output rows.

Let $\KL$ concatenate $C^j L_i$ through each assigned length and $\Obs$ stack $R_i C^j$ likewise. The $b_0$-square Hankel matrix $\Hk=\Obs\KL$ is invertible modulo $\ell$. Hence these columns are a basis of the image also over $\Z/\ell^b\Z$. Indeed a unit rank minor and vanishing larger minors split the image as a free direct summand, and the chosen columns reduce to a basis. If $G=0$ omit the entire image calculation.

\lead{Structured solve}Reverse columns within each block of $\Hk$ to obtain a block Toeplitz matrix $T$. Let $S,Z$ be block downward shifts for its row and column lengths. Then $ST-TZ=EF\tr$ has rank at most the sum of the block counts since only first rows or last columns in each block can survive. These boundary factors are explicit. For $X=T^{-1}$,
\[
 XS-ZX=XEF\tr X,\qquad
 X-ZXS\tr=(XE)(F\tr XS\tr)+X(I-SS\tr).
\]
Indeed $X(ST-TZ)X=XS-ZX$. The last term needs only the first column of each block. Iterating this identity expresses every block as sums of lower times upper triangular Toeplitz products. A term $uv\tr$ contributes $\sum_{j<s}Z^juv\tr(S\tr)^j$. Applying all terms to $O(m)$ right sides costs $\soft(m^\omega s)$ ring operations by two matrix polynomial convolutions with zero padding to length $O(s)$, reversing for correlations. The same bound holds for a transpose, or a rectangular block Hankel product.

Initialize modulo $\ell$ by field inversion. To double precision use $X'=X(2I-TX)$ with any structured lift of the old inverse. Obtain new exact generators by applying this expression and its transpose to $E,F$ and the block starts, using the new boundary factors at the new precision. The residual squares. Repetition costs $\soft(m^\omega s H+n^\omega)$ bits.

\lead{Batched powers}Use coordinates $\Obs z$ for an image panel $z$. A jump by $s$ acts by $(\Obs C^s\KL)\Hk^{-1}$. The panel $[GU,\ldots,C^{s-1}GU]$ in these coordinates is block Hankel. The first $s$ outputs from $V\tr$ are similarly obtained by applying the stack of $V\tr C^j$ to $\KL\Hk^{-1}\Obs z$, using the block Hankel product of the stack with $\KL$ first. All these data use only $O(s)$ powers of short starts, obtainable by doubling in $\soft(n^\omega sB)$ bits. Their short representations may be extended to full modular precision at cost $\soft(m^2 s H)$.

Thus $O(m)$ jumps give the first $n$ moments $V\tr C^i GU$. Conversely evaluate $\sum C^i GU\Theta_i$ by Horner in blocks of $s$ coefficients using the same jumps. Both cost $\soft(m^{\omega+1}sH)$, at most $\soft(n^{2+.30\omega}B)$. To change back to ambient coordinates use $\KL$ on $O(m)$ columns split into $O(m)$ digits of $O(sB)$ bits. Since $m^2=O(n)$ this costs $\soft(n^\omega sB)$. No $n$-square matrix is inverted directly at $H$ bits.

Write $\Delta f(x,z)=(f(x)-f(z))/(x-z)$. Convolve the first $n$ moments just obtained with $D=\chi_C$ at infinity and take the polynomial part. This yields $V\tr\adj(xI-C)GU$, exactly by centering at a sufficiently large $O(H)$-bit modulus. All moments and coefficients involved have this height by the growth bound. Now
\[
 h(x)V\tr\adj(xI-C)U
   =V\tr\adj(xI-C)GU + D(x)V\tr\Delta h(x,C)U .
\]
The second term uses only short powers. Divide by the monic $h$ to obtain
the first answer of \eqref{eq:transfer}. For the second, perform the monic
division $\Psi=h\Theta+\rho$ entrywise in $(\Z/\ell^b\Z)[x]$. Apply the
image calculation to $\Theta$ and evaluate the degree-$<s$ remainder on
the short $U$ stack by digit splitting as above. These additional costs
fit $\soft(m^2 nH+n^\omega sB)$.

\end{proof}

\subsection{Removing the target roots by a low-rank change}

\begin{proposition}\label{prop:small}
All roots of algebraic multiplicity at most $m=\lceil n^{.30}\rceil$ admit
certificates of the claimed heights computable in $\soft(n^3B)$ bits of work.
\end{proposition}
We prove the proposition over the next three subsections.
Return to the original $A$. Process roots of algebraic multiplicity at most $m$ in dyadic groups $(a/2,a]$ with $a\le 2m$, using their square-free polynomial $Q$ of degree $g$. Then $ag\le2n$. Find a pilot prime preserving $\rad\chi_A$ as in Section~\ref{sec:primes}. In a superdiagonal Frobenius decomposition of $A$ over that field, every target root can occur only among the first $a$ blocks in descending divisibility order. Replace the characteristic polynomial of each such block by $(x-c)^{\deg f_i}$ for one field element $c$ outside the spectrum. This changes only its last row. Undo the similarity and lift these updates to small integer $U,V$ of width $a$, padding by zeros if needed. Then
\begin{equation}\label{eq:lowZ}
 C=A-UV\tr,\quad D=\chi_C,\quad
 Z=D I_a-V\tr\adj(xI-C)U,\quad (D,Q)=1.
\end{equation}
Coprimality holds by reduction at the pilot prime. The letter $D$ in this construction denotes this characteristic polynomial, distinct from the eventual scalar in \eqref{eq:cert}. Compute $D,Z$ by Lemmas~\ref{lem:char} and~\ref{lem:transfer}. Choose the lifting prime also avoiding $\operatorname{Res}(D,Q)$.

At a target root $\lambda$, $(\lambda I-C)^{-1}U$ maps $\ker Z(\lambda)$ isomorphically onto $\ker(\lambda I-A)$, with inverse $V\tr$. This follows by substitution in both equations. In particular, the pilot prime need not preserve the geometric multiplicities of these roots.

\subsection{Simultaneous rank decisions by scaled minors}
Fix $Q$ from \eqref{eq:lowZ}. Put $M=xI-C$ and $T=Z/D$. For ordered index sets $I,J$ of size $j$,
\begin{equation}\label{eq:minor}
 D\det T_{I,J}=
 \det\begin{pmatrix} M&U_J\\ V_I\tr &(I_a)_{I,J}\end{pmatrix}.
\end{equation}
This follows by a Schur complement, including $j=0$. It is an integer polynomial of degree at most $n$ and height $O(H)$ by determinant expansion. The bound continues to hold after monic reduction. This scaling prevents a factor of $j$ in the working precision.

\lead{Pivot tree}Initially take the whole $Q$ and empty $I,J$. At a node with factor $q$ of degree $e$, the selected minor is nonzero on every root. For all available row and column pairs compute the one-row, one-column extensions \eqref{eq:minor} reduced modulo $q$. Scan them in row order. Split off the roots where the current extension is nonzero into a child using a gcd with the remaining factor. Send them to the next level with that pivot appended. The residual roots on which no extension works form a leaf with rank exactly $j$, by the Schur complement rank formula.

Each root encounters at most $a^2$ tests along its path. A row that has
failed in every remaining column is zero in the Schur complement and stays
zero under subsequent pivots. Omit it from later tests. Each pivot row is
itself removed.

Sieve once as in Section~\ref{sec:primes} and retain a common list of
primes above $10n^2$ of total bit length $O(nH)$. For a residual factor
of degree $e'>0$, reduce the test polynomial to that factor in $\soft(eH)$
bit operations. A zero remainder needs no modular tests. Otherwise use
a prefix of the list of total bit length $O(e'H)$ exceeding the cofactor
resultant bound plus the reconstruction height. The primes attaining
the minimum gcd degree give the monic gcd by CRT in $\soft((e')^2H)$
bit operations. Since $(e')^2\le ge'$, charging each test to its $e'$
roots gives $\soft(a^2g^2H)$ for all gcds. The extra reductions over
$O(a)$ levels cost at most $\soft(a^3gH)$. Propagate matrices to children
by remainder trees.

\lead{Border computation}Over $(\Z/\ell^b\Z)[x]$, use degree-$<e$ representatives of $Z$. Interpolate all raw extensions from $O(ae)$ distinct small nodes. At each node use the formula $\det(B)Z_{22}-Z_{21}\adj(B)Z_{12}$ for pivot block $B$. Villard's division-free algorithm \cite{Vill} and reverse differentiation of the determinant give $\soft(a^\omega)$ ring operations even at singular nodes. Reduce by $q$, multiply by $D^{-j}$ there and center. Inversion lifts from the field by Newton iteration. By \eqref{eq:minor} this is exact. Total work is $\soft(a^{\omega+2}gH)$, within $\soft(n^3B)$ since $a\le 2n^{.30}$, $ag\le2n$ and $.30(\omega+1)<1$.
Here reverse differentiation applies to additions, subtractions and products
in the ring. The adjoint of a matrix product uses two transposed products.
One can differentiate the ring computation before implementing the individual
products by lifts. This needs no inversions of determinants of the sampled
pivot blocks. The interpolation nodes have pairwise unit differences since
$\ell>10n^2$. Evaluating and interpolating the entries by trees costs
$\soft(a^3eH)$ per node of the pivot tree.

\subsection{Returning to the original coordinates}
At a leaf define $\delta=D\det T_{I,J}$. For each free column $f\notin J$ set
\[
 y_f=\delta,\qquad y_J=-\delta T_{I,J}^{-1}T_{I,f},
 \qquad y_h=0\quad(h\notin J\cup\{f\}).
\]
These entries are signed scaled replacement minors, computable in the same evaluation batches as the borders. All equalities are at the roots of the leaf polynomial $q$. With $j=0$ take $y=D e_f$. The vector $w=M^{-1}U y$ is an eigenvector by \eqref{eq:lowZ} and $V\tr w=y$. Its coordinate $l$ is given at the root by
\[
 \det\begin{pmatrix}
 M&U_J&U_f\\
 V_I\tr &(I_a)_{I,J}&(I_a)_{I,f}\\
 -e_l\tr&0&0
 \end{pmatrix}.
\]
This formula follows by eliminating $M$ and then the selected minor. Thus $w$ has integral representatives of height $O(H)$ and degree $<\deg q$. The free rows of $V\tr$ supply the certificate \eqref{eq:cert} with scalar $\delta$. There are exactly $a-j$ independent columns.

\lead{Avoid separate ambient products}Pack the leaf panels $y$ into the first $a-j$ columns, filling the remaining columns with zeros. Sum the representatives weighted by $Q/q$ over the leaves to get a polynomial panel $Y$ of degree below $g$. Use a balanced tree with the rule $Y_1 q_2+Y_2 q_1$ at a merge. Conceptually do the same with $w$, giving $W$. This preserves $O(H)$ height. We have
\[
 (xI-C)W=UY,\qquad (xI-A)W=0\pmod Q .
\]
Hence the leading coefficient $B_0=[x^{g-1}]W$ satisfies
\[
 B_0=-Q(C)^{-1}\sum_{i<g} C^i UY_i .
\]
Indeed in the first identity the unreduced difference is $Q B_0$, so substitution on the left by powers of $C$ proves the formula.

Compute $B_0$ modulo the lifting prime power by \eqref{eq:transfer} applied to $\Psi=-Q^{-1}Y\bmod D$, then center. Here $Q^{-1}$ is computed modulo $D$ over the prime-power ring, which is possible since the lifting prime avoids the resultant. Cayley--Hamilton justifies this substitution. Comparing coefficients in the second identity gives
\begin{equation}\label{eq:expand}
                    W=\Delta Q(x,A) B_0.
\end{equation}
Here the original $A$ is essential. Using $C$ alone would lose the term due to $U Y$. Expand by Lemma~\ref{lem:digits} below with width $O(m)$ and $ag\le 2n$. Reduce to each leaf using remainder trees, keeping the scalar $(Q/q)\delta\bmod q$ in \eqref{eq:cert}. This completes all low algebraic multiplicities at soft-cubic cost. This proves Proposition~\ref{prop:small} subject to the following expansion lemma.

\subsection{Expanding iterates by splitting the starting columns}\label{sec:digits}

\begin{lemma}\label{lem:digits}
Let $n^{.30}\le m_0\le n^{.499}$ up to constant factors and let
$s_0=\lceil n/m_0\rceil$. For $K=O(m_0)$ starting columns of $O(H)$-bit
integers with $Kg=O(n)$, the first $g$ iterates under $A$ can be
computed modulo an $O(H)$-bit integer for $\soft(n^3 B)$ bit operations.
\end{lemma}
\begin{proof}
Write $m,s$ locally for $m_0,s_0$.
\lead{Giant steps and digits}First compute $A^s$ exactly by binary
powering. Every intermediate power $A^j$, $0\le j\le s$, has height
$O(sB)$ by the row-sum bound. Thus this step costs $\soft(n^\omega sB)$,
which is below cubic since $s=O(n^{.70})$ and $\omega<2.26$.

To obtain starts spaced $s$ steps apart, keep the current $K$ columns
modulo the requested $O(H)$-bit integer. Split each into $O(m)$ digits
of $O(sB)$ bits. Multiply the exact $A^s$ by these $O(Km)$ digit columns
in batches of $m$ using the permuted form of \eqref{eq:thin}. Recombine
the shifted products and reduce modulo the requested integer to obtain
the next start. Since $Kg=O(n)$, there are $O(1+m/K)$ batches of starts,
with $O(m)$ start columns in total. The work for the giant steps is
\[
 \soft\big(n^2 sB(1+m/K)K\big)=\soft(n^3B).
\]

\lead{Short powers on many digits}Concatenate the digit columns to form
$Z$ of width $O(m^2)$. Compute $A^j Z$, $0\le j<s$, exactly by a fresh CRT
of $O(sB)$ bits, which suffices by growth of the powers. For each prime
use \cite{NPV} to write $A=P\diag(C_i)P^{-1}$ in superdiagonal companion form,
with degrees $a_i$ in descending divisibility order. Compute $P^{-1}Z$.
Let $P_i$ and $Z_i$ denote the corresponding column and row panels.

In a companion block $C_i^j Z_i$ consists of rows $j,\ldots,j+a_i-1$
of the row sequence initialized by $Z_i$ and continued by its recurrence.
For each digit column extend by fast series division. Thus the contribution
at $j$ is the coefficient of $x^{a_i-1+j}$ in the product of the reversed
$P_i$ row polynomial and the sequence polynomial. These correlations can
be summed over many blocks in one polynomial matrix product.

\lead{Long and short blocks}For the first $m$ blocks split the $P_i$ rows
into chunks of length $s$. For each chunk take the corresponding sequence
window of chunk length plus $s-1$. For a chunk of length $u$ shift its
reversal by $x^{s-u}$ so each requested
coefficient is at $s-1+j$. There are $O(m)$ chunks. This is an
$n\times O(m)$ by $O(m)\times O(m^2)$ product of length $O(s)$.
For $i>m$, group indices $b\le i<2b$ dyadically starting with $b=m+1$. Compute only $a_b$ terms
per group in batches of $m$ blocks. Every summand satisfies $f_b$, so
extend the sum to $s$ by its recurrence. Since $b a_b\le n$, the cost per
group is $\soft((b/m)nm^2a_b+n m^2s)=\soft(n^2m)$ by \eqref{eq:thin}.

Here $\log_n m+\log_{m^2}m\le .999$ up to rounding. Field setup
$\soft(n^\omega)$ fits $\soft(n^2m)$. Multiplying the latter by $sB$ and
recombining the digits gives the claim. Input, output and CRT costs are
linear up to logarithms in the $O(n^3 B)$ digit volume.

\lead{Recombination cost}Each output coordinate is the sum of $O(m)$
shifted digit results of $O(sB)$ bits each. Carries propagate in a single
pass in base $2^{\lceil sB\rceil}$, or by a balanced tree of concatenations
and additions. This costs $\soft(H)$ per coordinate. For the sequence
extensions inside the field, the sum of the initial lengths is $n$ and
each block extends by at most $s$ terms. With $O(m^2)$ digit columns the
work is $\soft(m^2(n+ns))=\soft(n^2 m)$ per prime.
\end{proof}
If all required iterates have known height $O(H)$, choosing a sufficiently
large modulus and centering gives them exactly. The same observation
applies after convolving with a monic polynomial of height $O(H)$.

\section{Large algebraic multiplicities and the completion}\label{sec:high}
Put $m=\lceil n^{.30}\rceil$ and $s=\lceil n/m\rceil$. Let $\Phi$ be the product of $x-\lambda$ over distinct eigenvalues of algebraic multiplicity above $m$. Its degree is at most $s$. Evaluate $\Phi(A)$ by short powers and CRT, then choose a prime preserving its rank and the square-freeness of $\rad\chi_A$. Both tasks fit $\soft(n^3B)$ by Sections~\ref{sec:primes}--\ref{sec:char}.

\lead{Why one prime suffices}At every root of $\Phi$, nullity cannot decrease under reduction at any prime of a splitting field, by the vanishing minors. All the reduced roots are distinct since the radical remains square-free. The sum of the nullities is the nullity of $\Phi(A)$ in both characteristics. Equality of the sums forces equality at every root. The local companion factors therefore identify exactly the groups of geometric multiplicity $k$. Take the corresponding coprime products by successive quotients of their radicals and gcds with $\Phi$, then Hensel lift the groups in $\Phi$. They are integral factors by conjugacy, so centering at sufficiently many bits recovers them. No irreducible factorization over $\Q$ is needed.

In particular the geometric multiplicities used below are known before
the completion is formed.

\subsection{A nonsingular system for a group of roots}\label{sec:complete}
Write $q_k$ for the factor of $\Phi$ of nullity $k$. Group nonempty factors
in dyadic intervals of $k$. In one such interval take $K$ to be the largest
nullity actually present, $Q=\prod q_k$ and $g=\deg Q$. Then
$K/2<k\le K$, $Kg\le2n$, and $g\le s$.
In the Frobenius similarity modulo the chosen prime $\ell$, take the last
coordinate columns and the first coordinate rows of the first $K$
superdiagonal blocks for input and output. Undo the similarity and lift the
two sets of vectors to small integral representatives. At a root of $q_k$
the first $k$ inputs span the dual of the left kernel by pairing, and the
first $k$ output rows restrict to a basis of the dual of the right kernel.
Indeed the left and right eigenvectors of a companion matrix have nonzero
last and first coordinates respectively. These are simultaneous assertions
over the algebraic closure of the residue field.

Adjoin $K-k$ companion blocks of $q_k$ to $A$ for each $k$, one for each
channel $k+1,\ldots,K$. Denote the padded matrix by $A_*$, of order
$N\le n+Kg\le3n$, and the lifted input and output matrices by $U,V$,
both of size $N\times K$. On the new block for channel $j$ put the last
coordinate vector in column $j$ of $U$ and the first coordinate vector
in column $j$ of $V$, with zeros in the other columns. Define
\[
 C=A_*-UV\tr,\qquad D=\chi_C\bmod Q,\qquad G=Q(C).
\]
At a target root the padded nullity is $K$. The restrictions of the
two channel maps are block triangular and invertible modulo $\ell$.
To see why this implies invertibility of $\lambda I-C$, apply the left
kernel of $\lambda I-A_*$ to $(\lambda I-A_*+UV\tr)z=0$. This forces
$V\tr z=0$, whence $z$ lies in the right kernel and is zero.
Thus $\ell\nmid\det G$, by the resultant identity
$|\det G|=|\operatorname{Res}(Q,\chi_C)|$, and $D$ is a unit modulo
$Q$ over $\Q$ and over the residue field.

Use $\RR=\Z[x]/(Q)$, $\RR_\Q=\Q[x]/(Q)$ with representatives of degree
less than $g$, and put $\alpha=Q'$. For the rest of the exact computation
let
\begin{equation}\label{eq:data}
\begin{aligned}
 T&=\Delta Q(x,C)U, &Y&=(xI-C)^{-1}U=-G^{-1}T,\\
 W&=DY=\adj(xI-C)U\bmod Q, &V\tr W&=D I_K,\qquad (xI-A_*)W=0 .
\end{aligned}
\end{equation}
The first line follows from $(xI-C)T=-GU$ in the quotient. For the
second, $V\tr$ is injective on the padded kernel over $\C$ since
$\lambda I-C$ is invertible there. Its inverse onto that kernel sends
$a$ to $Y(\lambda)a$, by substitution. Restrict $W$ to its first $n$
rows and first $k$ columns modulo $q_k$. The first $k$ channels see no
active dummy vectors. Hence the restriction and the corresponding
original columns of $V$ satisfy \eqref{eq:cert}.

\lead{Height after padding}
Write $d_k=\deg q_k$. Choose $R=2^{O(B)}$ large enough that
$|[x^i]q_k|\le R^{d_k-i}$, using the root bound. On each companion block
use the diagonal scaling $S=\diag(1,R,\ldots,R^{d_k-1})$, and identity on
the original rows. The transformed $S^{-1}CS$ has norm $2^{O(B)}$, since
the two channel maps stay small. Thus $C^i$ has height $O((i+g)B)$,
and the roots of $\chi_C$ have magnitude at most $2^{O(B)}$. The same
similarity applied to the adjugate costs only $O(gB)$ extra bits per
entry. Consequently $D,W$ have height $O(H)$ by the monic remainder bound in Section~\ref{sec:primes}.

The same power bound holds for $A_*$. Lemma~\ref{lem:char} computes $D$
in $\soft(n^3B)$ bit operations. The matrices $G,T$ and the first $g$
iterates on $U$ have height $O(gB)$. By Section~\ref{sec:primes} they
cost $\soft(n^\omega gB)$, using $Kg\le2n$.

\subsection{Few columns}\label{sec:few}
Suppose $K<n^{.499}$. Comparing leading coefficients as in
\eqref{eq:expand} gives
\begin{equation}\label{eq:compact}
 Z=-G^{-1}D(C)U,\qquad W=\Delta Q(x,A_*)Z,\qquad Z=[x^{g-1}]W .
\end{equation}
Work modulo a power of the good prime of $v=\Theta(H)$ bits. Choose base height $u=\Theta(\max(K,g)B)$ sufficiently large for $G$ and the prime, and increase $v$ if necessary so $v\ge u$. Form the right side $D(C)U$ before inversion by digit splitting. Its stacked scalar coefficient matrix has $K$ columns, hence $O(Kv/u)=O(n)$ digit columns. Use \cite[Lemma~4.2]{ZW} with these $K$ right sides at full precision, since $Kv=O(nu)$ and the prime avoids $\det G$ by the resultant. Total cost is $\soft(n^{\omega+o(1)}u)$, within cubic since $\max(K,g)=O(n^{.70})$. Centering is exact by the bound on $W$.
The first $n$ rows of the second expression in \eqref{eq:compact} use
only $A$ and the corresponding rows of $Z$. Apply Lemma~\ref{lem:digits}
with $m_0=\max(m,K)$ and convolve with $Q$. This costs $\soft(n^3B)$.

\subsection{Few roots}\label{sec:schur}
Suppose $g<n^{.499}$. We now treat $T$ as its $N\times Kg$ coefficient
array. The problem is to form $-D G^{-1}T$ in the quotient. The same
compression used here will provide a projection in the balanced case.

For $G_0=G$ of initial height $u_0=O(gB+\log^4(2n))$, use the nonsingular compression of \cite[Section~3, (10)]{ZW}. At order $n_i$ and height $u_i$, write $b_i=\lceil\log_2(2n_i)\rceil$. Including its unimodular coordinate changes in the maps, the exact identity is
\[
 \sigma_iG_i^{-1}=L_i+P_iG_{i+1}^{-1}R_i,\qquad
 n_{i+1}=O(n_i/b_i),\qquad u_{i+1}=C b_i u_i .
\]
All new integer data have height at most $u_{i+1}$ and $\sigma_i\ne0$. Use the deterministic Smith procedure of \cite{ZW} on the leading block needed by that construction. This costs $\soft(n_i^{\omega+o(1)}u_{i+1})$ per level. At a fixed cutoff use the determinant and adjugate as the last term. The orders at least halve above that cutoff and there are $o(\log n)$ levels, since the shrinkage factor tends to infinity. Thus $\sum n_i u_{i+1}\le n^{1+o(1)}gB$.

Compute
\[
 X_i=P_0\cdots P_{i-1}L_i,\qquad Z_i=R_{i-1}\cdots R_0 T,\qquad
      G^{-1}T=\sum_i\frac{X_i Z_i}{\prod_{j\le i}\sigma_j}.
\]
The maps and running products have height $O(u_{i+1})$ by geometric growth, using unscaled integer products. Build the two chains with square tiles for $\soft(\sum_i n n_i^{\omega-1}u_{i+1})\le n^{\omega+o(1)}gB$. Choose a prime excluding the determinant and all $\sigma_i$ by the same sieve as before. For this use $g=O(n^{.499})$, so even $n^{1+o(1)}gB$ is below $nH$ for large $n$. Work modulo a power with $O(H)$ bits.

Let $w=\lfloor n^{.50-\nu}\rfloor$ for $\nu=.0005$. At $n_i\le w$ reduce the two factors to full modular precision, use \eqref{eq:thin} and pay $\soft_\nu(n^2 H)$ per level. At $n_i>w$ tile the inner dimension at $w$ using the actual input heights. Total cost there is
\[
 \soft_\nu\left(\sum_i n^2(n_i/w)u_{i+1}\right)
                \le n^{3+o(1)}gB/w .
\]
Then apply the scalar inverses, multiply by $-D$ and reduce and center. Since $g/w=O(n^{-.0005})$, the result costs
$\soft(n^3B)$. In applying \eqref{eq:thin} the outer dimensions are
padded to order $O(n)$. The prime can be chosen to avoid the listed
integers by product trees, since their total height is $n^{1+o(1)}gB$.
The remaining case satisfies
\begin{equation}\label{eq:balance}
             n^{.499}\le K,g\le2n^{.501},\qquad Kg\le 2n .
\end{equation}

\section{Balanced groups and two kinds of correction}\label{sec:balanced}

In the range \eqref{eq:balance}, the straightforward digit expansion at
$K=g=\sqrt n$ leads to $\log_n(\sqrt n)+\log_n(\sqrt n)=1$.
We instead perform the expansion on all columns at reduced precision
and on a smaller collection of combinations at full precision.

\begin{proposition}\label{prop:bal}
For the completion of Section~\ref{sec:complete} satisfying \eqref{eq:balance},
the full matrix $W$ in \eqref{eq:data} can be recovered deterministically
in $\soft(n^3B)$ bit operations.
\end{proposition}
We prove the proposition in this and the next two sections.
Write $Y_j,W_j,U_j$ for columns. The role of $D$ is twofold. It gives
a common denominator for $Y$ and turns a high-precision correction
into an integral product.

\subsection{An identity for exact recovery}\label{sec:identity}
Set
\[
 t=\lceil n^{.99}B\rceil,\quad S=\lceil n^{1.20}B\rceil,\quad
 r=\lceil n^{.31}\rceil,\quad d=2^{\lceil .21\log_2 n\rceil}.
\]
Hence $S/d=O(t)$ and $gH/r=O(n^{1.191}B)=o(S)$. Treat bounded orders directly. Write $M$ for a power of $\ell$ of $C_0t+O(\log\ell)$ bits. Choose the fixed $C_0$ after the bounds below, independently of $n,B,p$. Logs are binary.

\lead{Two different column spaces}We construct an integer coordinate selector $E$ with $O(n^{.301})$ columns and a polynomial matrix $J$ with $O(n^{.322})$ columns. We compute $WE,WJ$ exactly, and $Y\bmod M$ on \emph{all} columns. For every remaining column $j$ construct
\[
 b_j=\alpha\beta_j,\quad 0\ne\beta_j\in\Z[x],\quad
 \deg\beta_j<d,\quad \Ht\beta_j=O(t).
\]
For the moment assume the following two conclusions, stated columnwise. There is an integral $h_j$ of height $O(H)$ with
\begin{equation}\label{eq:finite}
             L_j=b_jY_j-YE h_j\in\RR^N.
\end{equation}
Independently we obtain a dyadic $X_j$ with denominator $2^q$, $q=O(H)$, such that $c_j=D X_j$ has $O(H)$-bit dyadic coefficients and
\begin{equation}\label{eq:real}
    F_j=b_jY_j-WJ X_j,\qquad \|F_j\|_{\max}\le2^{O(t)}.
\end{equation}
Here and below this norm on polynomials is the maximum coefficient magnitude. The integer parts of $X_j$ may have $O(gH)$ bits.

\lead{Joining the two}In \eqref{eq:finite}--\eqref{eq:real} and throughout
the reconstruction, reduce polynomial products modulo $Q$ and use
degree-$<g$ representatives. Compute $L_{0j}$ from \eqref{eq:finite} by
reducing each coefficient of $L_j$ modulo $M$ into $[0,M)$. In the additive
quotient $\RR_\Q^N/\RR^N$ we have
\begin{equation}\label{eq:join}
 \frac{F_j}{M}\equiv
 \frac{L_{0j}}M+(WE)h_j\frac{D^{-1}}M-(WJ)\frac{X_j}M
 \pmod{\RR^N}.
\end{equation}
Indeed $YE=(WE)D^{-1}$ in $\RR_\Q$, and $(L_j-L_{0j})/M\in\RR^N$.
Here $D^{-1}$ is the inverse in $\RR_\Q$. The congruence means equality
of coefficients modulo one after reduction by $Q$. Since $Q$ is monic
and integral, multiplication by an integral polynomial preserves this
congruence. We may therefore take fractional parts of the coefficients
of $D^{-1}/M$ and $X_j/M$ \emph{after} division by $M$. Centering
\eqref{eq:join} and rounding $MD(F_j/M)+(WJ)c_j$ recovers
$b_jW_j\bmod Q$ exactly at the precision specified in
Section~\ref{sec:center}.

\subsection{Selected combinations and modular precision}\label{sec:combos}

We use \eqref{eq:thin} with a fixed margin. Pad skipped columns to $K$ wherever needed. For the final products the dimensions are $N,w,K$ with $w=O(n^{.322})$, and $.322+.322/.499<.968$. At $l=O(g)$ and $v=O(H)$ the cost is $\soft(nKgH)=\soft(n^3B)$.

\lead{Selected combinations}For any integral $K$-row polynomial matrix $J_0$ of height $O(H)$, degree below $g$ and width $O(n^{.322})$, the leading coefficient of $WJ_0\bmod Q$ is
\begin{equation}\label{eq:select}
 Z_0=-G^{-1}\sum_{i<g} C^i U[D J_0\bmod Q]_i,\qquad
 WJ_0=\Delta Q(x,A_*)Z_0.
\end{equation}
Here $[\,\cdot\,]_i$ denotes the coefficient of $x^i$. For the first formula subtract $U(DJ_0\bmod Q)$ from $(xI-C)(WJ_0\bmod Q)$. The result is $QZ_0$. Evaluate on the left at $C$. The second formula follows by comparing coefficients in the homogeneous equation with $A_*$. This includes the identity $J_0=I$ if only the leading coefficient is required.

Use a power of $\ell$ of $\Theta(H)$ bits to exceed twice the output coefficient bounds. By \cite[Lemma~4.2]{ZW}, $b$ right- or left-hand sides at $v$ bits with $bv=O(nu)$ and $v\ge u$ cost $\soft(n^{\omega+o(1)}u)$ for $u$ bounding $\Ht G+\log(2N)$ and $\log\ell$. We may take $u=\Theta(n^{.72}B)$ throughout. Split the stacked coefficients on the right in \eqref{eq:select} into digits of $u$ bits to obtain $O(n)$ columns even for $J_0=I$. Multiply by the short stack of powers, recombine and query. All costs are below cubic by fixed powers. Centering recovers $Z_0$ exactly.

Apply \eqref{eq:select} to $E,J$ once they have been determined. To get $Y\bmod M$, expand the identity case only modulo $M$ and multiply by the scalar inverse of $D$ lifted by Newton iteration.

\subsection{The short iterations}\label{sec:short}
We give the expansion cost for Section~\ref{sec:combos}. We need the first $g$ iterates of either $O(n^{.322})$ starting columns at $O(H)$ bits, or $K$ starting columns at $O(t)$ bits. Use the proof of Lemma~\ref{lem:digits} with
\[
          m=\lceil n^{.498}\rceil,\qquad s=\lceil N/m\rceil .
\]
For large $n$, $g\le s$. No giant steps are needed. Digit columns of $O(sB)$ bits number at most
\[
 O\big(n^{.322} n^{1-.502}+n^{.501} n^{.99-.502}\big)
     =O(n^{.989})=O(m^2).
\]
Pad to a constant multiple of $m^2$. Powers of $A_*$ through $s$ have height $O((s+g)B)=O(sB)$, so field computations over a fresh CRT of total size $O(sB)$ reconstruct all digit iterates exactly. No prime quality condition is imposed in this calculation.

\lead{Cost per prime}Compute a Frobenius similarity over the field and apply its inverse to the digits. The sum of all companion degrees is $N$. For the first $m$ blocks, cut the row correlations into chunks of length at most $s$. There are $O(m)$ chunks. The product of reversed rows by the shifted recurrence windows is of shape
\[
             N\times O(m)\quad\text{by}\quad O(m)\times O(m^2)
\]
with polynomial length $O(s)$. The sum in \eqref{eq:thin} is $.498+.5+o(1)$. For successive dyadic groups of indices $b\le i<2b$ beyond the first $m$, let $a_b$ be the first degree, in descending divisibility order. In batches of $m$ blocks compute only $a_b$ terms, then extend their sum by the common recurrence of degree $a_b$. The work is
\[
 \soft((b/m)N m^2 a_b+N m^2s)=\soft(n^2m)
\]
since $ba_b\le N$. Recurrence extensions for the individual inputs, similarity setup and application also fit this bound, as $\omega<2.26$. Multiplying by $sB$ and recombining gives $\soft(n^3B)$. Finally convolve with $Q$ for \eqref{eq:select}.

Thus the full-width computation saves a power through precision, and the full-precision computation saves a power through width. Using both full parameters here would invalidate \eqref{eq:thin}.

\subsection{Selecting columns for the denominators}\label{sec:denom}
Let $\Gamma=\Z^N/G\Z^N$, on which $x$ acts by $C$. This is well defined since $GC=CG$ and $Q(C)=G$. Its log order is $O(gH)$. For column $j$ the map $\phi_j:\RR\to\Gamma$ sends $f$ to $f(C)U_j$. It represents precisely $fY_j$ modulo integral coefficients, up to a common injective map. Indeed
\[
 fY_j\equiv-\Delta Q(x,C)G^{-1}f(C)U_j \pmod{\RR^N}
\]
by the divided difference identity for $f$ and $(xI-C)Y_j=U_j$. The leading coefficient on the right is $-G^{-1}f(C)U_j$. Thus sums are integral exactly when the corresponding classes in $\Gamma$ sum to zero.

\lead{Selection}Process $j$ in order, initially with subgroup $L=0$. Select $j$ and enlarge $L$ by $\phi_j(\RR)$ if its incremental log order exceeds $S$. The selected coordinate columns form $E$. They number $O(gH/S)=O(n^{.301})$. For every skipped $j$ retain the upper triangular column Hermite basis of $I_j=\phi_j^{-1}(L)$ at that time. Its determinant is at most $2^S$. Every $\beta_j\in I_j$ also works for the final $L$. Since $L$ is stable under $C$, so does $\alpha\beta_j$.

\lead{Computing the tests}Use the $g$ powers of $C$ on each $U_j$ as a block of generators and concatenate to $B_c$. The top left block of the upper column Hermite form of
\[
                 \begin{pmatrix}0&I_{Kg}\\ G&B_c\end{pmatrix}
\]
is the relation basis. At a recursion node we hold the relation basis on the active interval modulo the already selected preceding blocks. For the left half use the leading square block, forcing later coordinates to zero. After processing the left, delete the selected left \emph{rows} from the parent basis, putting the right rows first. This projects the relations along the selected coordinates. Recompute upper column Hermite form and take its leading right-size square block. This forces the remaining unselected left coordinates to zero. The resulting basis gives precisely the right child. At a leaf the determinant gives the required incremental order.

\lead{Cost}Every such index is at most $|\Gamma|$, so the sum of row heights in reduced upper column form on $a$ coordinates is $O(a+gH)$. For the recomputation use row splitting as detailed in Section~\ref{sec:rel}. The cost $\soft(a^{\omega+o(1)}(1+gH/a))$ sums to at most $n^{\omega+.501+o(1)}B$ up to logarithms, since the sizes sum to $O(n)$ per depth.
The column Hermite convention and the height reduction needed at each
recursion node are detailed in Section~\ref{sec:rel}. Note that a skipped
column is never inserted into the accumulated subgroup.

\section{Approximating large complex values}\label{sec:project}

The selection by finite indices does not by itself control the coefficient
sizes of the rational solutions. We next construct $J$ independently of
$E$. Throughout this section $\Pi$ denotes an integral observation
matrix, with no orthogonality requirement.

\subsection{Detecting growth in a smaller matrix}
We need a short integer matrix $\Pi$ with at most $n^{.53}$ columns such that whenever $Gy=b$ over $\C$,
\begin{equation}\label{eq:detect}
          \|y\|_2\le 2^{O(t)}(\|b\|_2+\|\Pi\tr y\|_2).
\end{equation}
Here $\Pi$ is real. This avoids computing evaluations of all $NK$ entries of $Y$ at high precision.

Apply the nonsingular compression in \cite[Section~3, (6)--(10)]{ZW} as in Section~\ref{sec:schur}. At order $n_i$ and height $u_i$, set $l_i=\lceil\log(2n_i)\rceil$. New order and height satisfy $n_{i+1}=O(n_i/l_i)$, $u_{i+1}=O(l_i u_i)$, with $u_0=O(gB+\log^4(2n))$. Stop on first reaching order $m\le n^{.53}$. As in Section~\ref{sec:schur}, there are $o(\log n)$ levels and $n_i u_{i+1}\le n^{1+o(1)}gB$. Thus even the final transition uses height $O(n^{.971+o(1)}B)=o(t)$, and the sum of these heights is $o(t)$. Each step costs $\soft(n_i^{\omega+o(1)}u_{i+1})$. Products of the rectangular recovery maps can be formed at their actual heights by square tiles in $\soft(\sum_i n n_i^{\omega-1}u_{i+1})$, below cubic.

\lead{Control in both directions}Use the notation of \cite{ZW} locally. At each level pass the right side to the next level by the right recovery map together with the change of coordinates. After unimodular shears, write the current system as $A_0 y=b$ in top and bottom blocks. Let $z=M_1^{-1}Q_0 b$ be the next solution in \cite[(10)]{ZW}, writing $M_1$ for its smaller matrix. The recovery and forward identities are
\[
 \sigma y=\diag(K_0,0)b+P_0 z,\qquad
 z_2=y_2,\qquad z_1=J_1^{-1}R_0(b_1-B_1y_2).
\]
The second identity is the bottom recovery row. The third follows from the top row of \cite[(8)]{ZW}. Here $\|J_1^{-1}\|_{\max}\le2$, $\sigma\ge1$, and the remaining local maps, shears and inverse shears have norm at most $2^{O(u_{i+1})}$.

Compose to obtain $y=a+\Pi z/\sigma_*$ at the stopping level, where $\Pi$ is the product of the integer left maps including coordinate changes, $\sigma_*\ge1$, $\|a\|\le2^{O(t)}\|b\|$, $\Ht \Pi=O(t)$ and $\|z\|\le2^{O(t)}(\|b\|+\|y\|)$. Taking the inner product against $y$ gives $\|y\|^2\le\|a\|\|y\|+\|z\|\|\Pi\tr y\|$. Divide when $\|y\|\ge\|b\|$ and $y\ne0$ to prove \eqref{eq:detect}.

\subsection{Evaluation and bounds for minors}\label{sec:minors}
Let $\lambda_i$ run over the roots of $Q$. Write $D_i=D(\lambda_i)$, $\alpha_i=Q'(\lambda_i)$. Obtain integer upper bounds $e_i,f_i$ within $O(1)$ of $\Log(1/|D_i|),\Log(1/|\alpha_i|)$ by certified root refinement and doubling as in Section~\ref{sec:moments} and Appendix~\ref{sec:roots}, where $\Log v=\max(0,\log v)$. Nonzero integral resultant and discriminant give
\[
           v_i=H+e_i,\qquad \sum_i v_i=O(gH),\qquad
                         \sum_i f_i=O(g^2 B).
\]
Root labels can be paired under conjugation by isolation. Use the same decisions on a pair. The root work fits $\soft(n^3B)$ even when requesting $O(gH)$ bits per root.

\lead{Computing the projected matrices}Obtain $\Pi\tr W=-D(\Pi\tr G^{-1})T$ exactly by querying $m\le n^{.53}$ rows at $O(H)$ bits. Split the resulting rows into $u$-bit digits before multiplying the $N$ by $Kg$ short coefficient panel of $T$, as in Section~\ref{sec:combos}. Center at an adequate modulus by the height bound on $\Pi\tr W$.

For $Z_i=\Pi\tr Y(\lambda_i)$ target absolute error 1 per entry before rounding. Use powers $\lambda_i^j/D_i$ at $O(v_i)$ bits, with sufficiently large constant, so that the error of each weight is at most $2^{-C H}$. This follows from the root bound, the coefficient bound and division by $D_i$, with at most $2e_i+O(H)$ guard bits. Use an approximate Gaussian integer for each final entry, with absolute error at most 2. Flatten the coefficients of $\Pi\tr W$ as $mK$ rows of length $g$. Split the weights into signed $H$-bit digit columns, including fractional positions. There are $O(\sum_i v_i/H)=O(g)$ columns. Square tiles cost $\soft((mK+g)g^{\omega-1}H)$, below cubic. Scalar powers and recombination fit as well.

\lead{Minors}Every $a$ by $a$ minor of $Z_i$ has modulus
\begin{equation}\label{eq:minorbound}
                         \le 2^{C_1(v_i+a t)}.
\end{equation}
In a minor of $(\lambda_i I-C)^{-1}$ complementary minors introduce just one denominator $D_i$. Apply the scaling from Section~\ref{sec:complete} to the complementary minor. Its scaled determinant is at most $2^{O(H)}$. On undoing the scaling, common row and column indices cancel, leaving at most $a$ factors on either side, costing $O(agB)$ bits. Cauchy--Binet for $\Pi\tr$ and $U$ adds $O(at)$ bits including dimension factors. Expansion by subsets of perturbed entries gives the same bound with a larger constant for any entrywise perturbation of size $O(n)$.

\subsection{Pivoting and simultaneous interpolation}\label{sec:pivots}
Perform at most $r$ steps of complete pivoting on the rounded $Z_i$.
Stop if the active matrix is empty or its largest entry in modulus is at
most $2^t$. Choose an entry $p$ of maximum modulus and let $u$ be its
column. Divide its row by $p$ and round the resulting entries to obtain
a dyadic row $v$ with absolute error at most $1/(10|p|)$ per entry.
Keep the pivot coordinate exactly $1$ and all previous zeros exact.

Subtract $uv$ and round each residual entry to the nearest Gaussian
integer, breaking coordinate ties toward zero. The pivot column vanishes
exactly before rounding. Each entry in the pivot row has modulus at most
$|p|/(10|p|)=1/10$, so the row rounds to zero. All earlier pivot rows and
columns remain zero. Since $\|u\|_{\max}=|p|$, the entrywise error per
step is $O(1)$ and the maximum grows by at most a factor of three.
Make identical pivot choices on conjugate pairs, with conjugate rounded
data.

For any prefix of $a$ pivots the selected minor of the sum of the rank-one terms has determinant of modulus $\prod_{j\le a}|p_j|$ by triangularity. On these rows the remaining matrix is zero. Apply \eqref{eq:minorbound} with perturbations. If another pivot after $r$ steps would exceed the cutoff, apply the same argument to $r+1$ pivots. Since maxima grow by at most three, the putative last pivot satisfies
\[
 |p_{r+1}|^{r+1}3^{-r(r+1)/2}\le\prod_{j=1}^{r+1}|p_j|
                    \le2^{C_1(v_i+(r+1)t)} .
\]
As $r=o(t)$, its log modulus is at most $O(t+v_i/r)$. Consequently
\[
 Z_i=L_i R_i+E_i,\qquad \|E_i\|\le 2^{C_2(t+v_i/r)} ,
\]
with $R_i$ the $a_i'\le r$ normalized rows and $L_i$ the retained columns. This statement also covers zero steps. Let $S_i$ select the pivot columns, padded by zeros to width $r$. The first $a_i'$ columns of $R_i S_i$ form a unit upper triangular matrix with inverse norm $2^{O(r)}$. Pivoting costs $\soft(mKr\sum_i v_i)$, with exponent at most $.53+.501+.31+1.501<3$.

\lead{One integral polynomial matrix}For $f_i\le t$, take the first $r$ columns of $J$ to be the coefficientwise integer approximations with error at most 1, to
\[
            2^{C_3 t}\sum_{f_i\le t} S_i\,Q(x)/(x-\lambda_i).
\]
Use conjugate choices so the coefficients are real. Obtain rounding by approximating within $1/4$ first. At each included root, after division by $2^{C_3t}\alpha_i$, these columns differ from $S_i$ by at most $2^{-2t}$ for large $C_3$. For each remaining conjugacy orbit append one constant selector, shared by both roots in the case of a pair. Use real data and real rounding at real roots. There are $O(g^2B/t)=O(n^{.012})$ such roots. The total width is $O(n^{.322})$, the height is $O(t)$, and even direct summation of length-$g$ polynomials for each entry costs $\soft(Krg^2 H)$.

\subsection{From projected values to the full solutions}\label{sec:projected}
For root $i$ take the active $a_i'$ columns $J_i$ of $J(\lambda_i)$, using the constant selector block for an exceptional root. On the other roots the normalized block $J_i/(2^{C_3t}\alpha_i)$ is within $2^{-2t}$ entrywise of the active selector. The triangular estimate of Section~\ref{sec:pivots} and the inverse perturbation identity imply
\[
        H_i=(R_i J_i)^{-1}R_i,\qquad
           \|H_i\|\le2^{O(t)},\qquad R_i(I-J_i H_i)=0 .
\]
Indeed the normalized perturbation times the triangular inverse has norm below $1/2$. Pad $H_i$ by zero rows in the other positions and now use $J(\lambda_i)$ for the full block. If no pivot was taken use $H_i=0$.

Multiplying the error in Section~\ref{sec:pivots} by $I-J(\lambda_i)H_i$ bounds $\Pi\tr Y(\lambda_i)(I-J(\lambda_i)H_i)$. Its unprojected version solves the system with coefficient matrix $G$ and right-hand side $-T(\lambda_i)(I-J(\lambda_i)H_i)$ of norm $2^{O(t)}$. Apply \eqref{eq:detect}. For a sufficiently large fixed $C_4$ we obtain
\begin{equation}\label{eq:resid}
 \left\|Y(\lambda_i)(I-J(\lambda_i)H_i)\right\|
       \le 2^{C_4t+a_i},\qquad a_i=\left\lceil C_4 v_i/r\right\rceil .
\end{equation}
In particular $\sum_i a_i=O(gH/r)=o(S)$. Nothing in \eqref{eq:resid} requires the true nullspace projections of the original completion to be well conditioned.

\lead{Precision for later use}The matrices $H_i$ can be evaluated to absolute error $2^{-C v_i}$ for any fixed $C$ in $\soft((r^3+r^2 K)\sum_i v_i)$ plus the cost of evaluating $J_i$. Evaluate the active $K$-by-$r$ block directly by Horner in $\soft(Krg\sum_i v_i)$. The dyadic rows $R_i$ are exact data from the pivoting. For the normalized inverse start with the triangular inverse, computable by back substitution with $O(r+\log n)$ extra guard bits since each update grows by a constant factor up to polynomial index sums. More explicitly, absolute error per entry at a new row is bounded by the local error plus twice the sum of subsequent row errors. Correct the small perturbation by doubling the Neumann series, with $O(v_i)$ working bits. The series argument has norm $<1/2$, so $O(\log(2v_i))$ products suffice and $O(t+\log(2v_i))$ additional guard bits cover all scalings and polynomial factors.

\section{Multipliers and exact reconstruction}\label{sec:recover}

\subsection{A polynomial meeting both constraints}\label{sec:multi}
For each skipped $j$ we need a nonzero $\beta_j\in I_j$ of degree $<d$ with
\begin{equation}\label{eq:mult}
      \Ht\beta_j=O(t),\qquad 2^{a_i}|\beta_j(\lambda_i)|\le 2^{O(t)}
                        \quad\text{for every }i.
\end{equation}
There are $o(d)$ rows of real and imaginary constraints for indices with $a_i>t$, since $\sum_i a_i/t=O(n^{.201})$. Let their number be $b$ and put $l=d-b\ge d/2$ for large $n$. Since $d<g$ for large $n$, take the leading $l$-square block $F$ of the basis in Section~\ref{sec:denom}. Its columns are exactly a basis of the allowed coefficients of degree below $l$, and $\log\det F\le S$.

Make a $b$-by-$l$ integer matrix $R$ by rounding the real and imaginary rows of $(2^{a_i}\lambda_i^k)_{0\le k<l}$ to within 1. Use a diagonal $L$ with entries $2^{a_i+20t}$ on the two rows. Apply \cite[Proposition~A.1]{QS} to the nonsingular square integer matrix of order $d$
\[
                          \begin{pmatrix} F&0\\ RF& L\end{pmatrix}.
\]
Its log determinant is at most $S+O(\sum_i a_i)=S+o(S)$. The proposition supplies a nonzero column combination $(z,Rz+Lw)$ of norm at most $2(4/3)^{(d-1)/4}|\det|^{1/d}\le 2^{3t}$ for large $n$. Since $lB=o(t)$, every corresponding coordinate of $Rz$ has modulus at most $2^{a_i+4t}$. Thus $w=0$ and $z\ne0$. Read $z$ as the coefficients of $\beta_j$. The rounding error contributes at most $l2^{3t}$, and the omitted constraints hold by $a_i\le t$ and the root bound. This proves \eqref{eq:mult}, allowing exact zeros at roots.

\lead{Bit cost}Since $a_i=O(1+gH/r)=O(S)$ and $lB=o(t)$, the column bit lengths of the input are $O(S)$. Forming $RF$ directly costs $\soft(d^3S)$ per column $j$. The unconditional auxiliary bound of \cite{QS} is
\[
 \soft\!\left(d^4 S\exp(O(\sqrt{\log(2d)\log\log(4dS)}))\right).
\]
For every fixed $\eta>0$ the exponential is at most $O_\eta(d^\eta\log^{O_\eta(1)}(4dS))$ by the arithmetic--geometric mean inequality. Thus $K$ calls fit by $.501+4(.21)+1.20=2.541$. This use is uniform even for very large $B$. The primality theorem of \cite{QS} is not used.

\subsection{Computing integral relations}\label{sec:rel}
Let $b_j=\alpha\beta_j$ reduced modulo $Q$ for every skipped column. By Section~\ref{sec:denom}, $b_j(C)U_j$ belongs to the sum of $G\Z^N$ and the integral span of the columns of
\[
       B_1=[UE,CUE,\ldots,C^{g-1}UE].
\]
Put the $b_j(C)U_j$ in $B_2$. Use the upper column Hermite form of the matrix from Section~\ref{sec:denom} with $B_c$ replaced by $[B_1,B_2]$ and identity order adjusted. In the leading relation basis, projection to the $B_2$ coordinates is surjective, so its trailing diagonal block on those coordinates is identity. The negatives of the $B_1$ coordinates in these columns give $h_j$ with \eqref{eq:finite}. This follows by the leading-coefficient criterion of Section~\ref{sec:denom}.

\lead{Costs and orientations}In all Hermite calls we require upper column form with entries to the right reduced by the row pivot. Reverse coordinate order, use \cite[Theorem~1.2]{ZW} on the transpose and reverse the triangular basis correspondingly. All image matrices have full row rank. For a basis with long rows and total row height $O(a+gH)$ in Section~\ref{sec:denom}, split each row into digits of $u'=\Theta(1+gH/a)$ bits. Append carry columns $e_k-2^{u'}e_{k-1}$ for successive digits of each coordinate. These generate the kernel of recombination, so intersection with the first-digit coordinates, ordered first, gives the original image. The leading block of the new Hermite form is the answer. This also works after deleting and permuting rows.

For this section form $B_2$ by multiplying the short stack on $U$ by digit columns of the $b_j$ coefficients at base height $u=\Theta(n^{.72}B)$. The number of digit columns is $O(K(1+t/u))=O(n)$. For the Hermite computation split each long column into digit columns and impose extra bottom rows $z_i-2^u z_{i-1}=0$ on their coefficients. Forcing these extra rows to zero implements the old column. The auxiliary submatrix is unit triangular. The order stays $O(n)$, so the cost is $\soft(n^{\omega+.72+o(1)}B)$.

\lead{Shortening}Each entry obtained for $h$ has $O(gH)$ bits by the determinant bound. Replace it in $\RR_\Q$ by $h-D\lfloor D^{-1}h\rceil$, rounding coefficients. This preserves \eqref{eq:finite} and gives $O(H)$ bits by Section~\ref{sec:primes}. Construct the $g$-square multiplication matrix of $D$ by shifts modulo $Q$ in $\soft(g^2H)$ bit operations. Solve once against the coordinate vector of $1$ by \cite[Theorem~1.2]{ZW} in $\soft(g^{\omega+o(1)}H)$ bit operations. Cramer's rule bounds the resulting numerators and common denominator of $D^{-1}$ by $O(gH)$ bits. All shortening convolutions cost $\soft(n^{.301}K g^2H)$, below cubic.

\subsection{Rounding after division by the denominator}\label{sec:round}
For the skipped column $j$ put
\[
 c_j^*(x)=\sum_i \beta_j(\lambda_i)\,H_i[:,j]\,
                          Q(x)/(x-\lambda_i).
\]
These are real polynomials of degree below $g$ by conjugacy. At $\lambda_i$ their value is $\alpha_i\beta_j(\lambda_i)H_i[:,j]$. Their coefficient magnitudes are $2^{O(t)}$. By \eqref{eq:resid}--\eqref{eq:mult} we have the coefficientwise estimate
\[
                  \|b_jY_j-YJ c_j^*\|_{\max}\le 2^{O(t)}.
\]
Indeed the polynomial on the left before taking norms is the sum of the residuals in \eqref{eq:resid} for column $j$ multiplied by $\beta_j(\lambda_i)Q(x)/(x-\lambda_i)$. This is ordinary Lagrange interpolation with the derivative canceled. Even very close roots incur no reciprocal derivative loss here.

\lead{Round after division}A direct rounding of $c_j^*$ could suffer amplification by $Y$. Instead form
\[
 \eta_j=D^{-1}c_j^*=
    \sum_i \frac{\beta_j(\lambda_i)}{D_i}\,H_i[:,j]\,Q(x)/(x-\lambda_i)
                   \quad\bmod Q .
\]
Take $X_j$ dyadic with denominator $2^q$ and coefficient error at most $2^{1-q}$ from $\eta_j$, $q=C_5H$ rounded up. Compute $c_j=DX_j\bmod Q$ exactly. Then
\[
 c_j-c_j^*=D(X_j-\eta_j),\qquad
 YJ(c_j-c_j^*)=(WJ)(X_j-\eta_j).
\]
Both right sides are below 1 in maximum norm for large fixed $C_5$, by the $O(H)$ height bounds and monic reduction. Hence $c_j$ has $O(H)$-bit dyadic coefficients and \eqref{eq:real} holds. This estimate does not use any lower bound on $D_i$ beyond nonvanishing.

\lead{Cost}Each summand can be computed directly with $O(v_i)$ bits including all guards, for absolute error $2^{-q}/(4g)$ per coefficient. Synthetic division by $x-\lambda_i$ costs $O(g)$ steps with error amplification $2^{O(gB)}$. The estimate of $H_i$ in Section~\ref{sec:projected} allows arbitrary fixed guard constants. Sum the terms with an exact common dyadic denominator after rounding them to $q+O(\log n)$ fractional bits, using balanced additions so that the total integer lengths per coefficient per level cost $O(\sum_i v_i)$. The cost for this and the exact products $DX_j$ is $\soft(n^{.322}K g^2 H)$, with exponent at most $.322+.501+1.002+1<3$.

\subsection{Centering and removing the multipliers}\label{sec:center}
Choose $M$ so that $\|F_j/M\|_{\max}<1/8$. Evaluate \eqref{eq:join}
to error $2^{-C_6H}$ per coefficient modulo one for a sufficiently large
fixed $C_6$. Use $L_{0j}/M$ directly. For $D^{-1}/M$ and $X_j/M$,
take coefficientwise fractional parts exactly and then round to $C_7H$
fractional bits. In particular, the large integer parts of $X_j$ never
enter a full-width product.

Compute the products with the rounded factors exactly. Their errors are at most $2^{-C_7H+O(H)}$ by the height bounds and monic reduction. This gives the desired accuracy. Center coefficientwise in $[-1/2,1/2)$, multiply by $MD$ modulo $Q$, add $(WJ)c_j$, and round to integers. With $C_6$ large the final error is below $1/4$. The exact result is $b_j W_j$. The wide products in \eqref{eq:finite}--\eqref{eq:join} are all covered by \eqref{eq:thin} with the dimensions in Section~\ref{sec:combos}. The large scalar fractions use at most the cost allowed in Sections~\ref{sec:rel}--\ref{sec:round}.

\lead{Zeros of the multiplier}Put $q_j^-=\gcd(Q,\beta_j)$ monic, $q_j^+=Q/q_j^-$. Since $Q$ is square-free and $\beta_j\ne0$, $\deg q_j^-<d$ and $b_j$ is a unit modulo $q_j^+$ over $\Q$. To recover the part on $q_j^-$ use \eqref{eq:data}. Take all coefficients of $T_j\bmod q_j^-$ as right-hand sides for $G^{-1}$, then multiply by $-D$ modulo that factor. There are at most $Kd=O(n^{.711})$ right-hand sides across all skipped columns, within the $u=\Theta(n^{.72}B)$ budget at $O(H)$ bits. A power of $\ell$ suffices to center these exact remainders.

For the other part choose a small prime separately for each $j$ preserving separability of $Q$ and coprimality of $b_j,q_j^+$. Invert $b_j$ and recombine the two factors modulo a power of that prime at $\Theta(H)$ bits, then center. Skip constant factors. The gcds and prime choices cost $\soft(Kg^2H)$ by modular gcd and product trees as in Section~\ref{sec:primes}, using total prime length $O(gH)$ per column. Start the sieve above $2g$ and test square-freeness by a field gcd. Lifting uses scalar Newton inversion. The entrywise remainder and recombination work costs $\soft(NKgH)$. Together with the direct columns $WE$ this recovers every entry of $W$.

\subsection{Consequences and cost of the exact algorithm}\label{sec:endexact}
Write $Q(x)=\sum_{j=0}^g Q_j x^j$, $Q_g=1$, and write $W^{\rm top}$ for the top $n$ rows. Put $B_0=[x^{g-1}]W^{\rm top}$. By \eqref{eq:select} with the identity selector,
\[
        [x^{g-1-i}]W^{\rm top}=\sum_{h=0}^i Q_{g-i+h} A^h B_0,
                               \qquad 0\le i<g .
\]
Thus reverse the coefficients of $W^{\rm top}$ and divide the series by $z^g Q(1/z)$ modulo $z^g$. Its constant term is 1 and its reciprocal through index $g-1$ has $O(gB)$-bit coefficients. This produces exactly the Krylov matrix $[B_0,AB_0,\ldots,A^{g-1}B_0]$ for $\soft(nKgH)$. Conversely the same identity expands the homogeneous certificates. Projection to the first $k$ columns at the roots of $q_k$ is precisely the certificate of Section~\ref{sec:complete}.

\lead{Cost summary}The following ledger gives upper exponents of $n$ multiplying $B$, suppressing polylogarithms. A strict exponent below three can absorb a small fixed power required by a cited routine.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\hline
Operation & Upper exponent or bound\\ \hline
Inverse queries and large Hermite computation & $\omega+.72+o(1)$\\
Greedy Hermite recursion and Schur maps & $\omega+.501+o(1)$\\
Projected evaluation with digit columns & $.53+.501+1.26(.501)+1$\\
Pivoting on projected values & $.53+.501+.31+1.501$\\
Simultaneous multipliers for all columns & $2.541+\eta$\\
Forming the real coefficients and dyadic products & $2.825$\\
Short digit iterates, centering and full expansion & $\soft(n^3 B)$\\ \hline
\end{tabular}
\end{center}
Here $\eta$ can be any sufficiently small positive constant. The two uses of \eqref{eq:thin} at full output cost have fixed slack. In particular this proof never substitutes a polylogarithmic overhead for an arbitrary $n^{o(1)}$ factor at the endpoint.

This proves Proposition~\ref{prop:bal}. Restriction to the factors $q_k$
uses remainder trees, with $\soft(nKgH)$ bits of work. There are only
$O(\log n)$ groups. Together with Proposition~\ref{prop:small} and
Section~\ref{sec:high}, this proves the first assertion of
Theorem~\ref{thm:main}. The expansion argument uses the completion
data in \eqref{eq:data}. Its conclusion about Krylov matrices need
not extend to arbitrary input pairs satisfying $Q(A)B_0=0$.

\section{Numerical evaluation by scaled moments}\label{sec:moments}

We now start only with the certificates in Definition~\ref{def:cert},
their height bounds and the multiplicities. Exact arithmetic and
fixed-precision arithmetic play different roles. Exact congruences will
certify that centering is safe. Once this is known, absolute errors
propagate through ordinary polynomial operations.

\begin{proposition}\label{prop:num}
From these data, individually normalized columns at all the labelled
roots can be approximated deterministically to Euclidean error $2^{-p}$
in $\soft(n^2P)$ bit operations, including the cost of root refinement.
\end{proposition}

\subsection{Aggregate bounds and available precision}
Fix one certificate $q,W,D,V$ of degree $d$ and width $k$. For a column
$w$ and the distinct roots $\lambda_i$ of $q$ put $w_i=w(\lambda_i)$,
$D_i=D(\lambda_i)$. Use nonnegative integer upper estimates
\[
 e_i=\Log(1/|D_i|)+O(1),\qquad
 h_{ij}=\Log(1/|\lambda_i-\lambda_j|)+O(1),\qquad
 h_i=\sum_{j\ne i} h_{ij}.
\]
We may use symmetric $h_{ij}$. The following bounds will be used repeatedly.
\begin{equation}\label{eq:agg}
 \sum_i e_i=O(dH),\quad \sum_i h_i=O(d^2B),\quad
 |D_i|/\|V\|_2\le\|w_i\|_2\le 2^{O(H)} .
\end{equation}
The nonzero integral resultant and discriminant bound the sums of negative
logarithms by the sums of the positive ones. Each positive logarithm is
$O(H)$ for values of $D$ and $O(B)$ for distances. The last two inequalities
use \eqref{eq:cert} and the root bound. The same argument on $\rad\chi_A$
gives a global separation lower bound $\sigma=2^{-O(nH)}$.

Request $C(p+nH)$ bits per root by Appendix~\ref{sec:roots}. Match the
roots for different partitions by sorting into square cells of side
$\sigma/16$ at accuracy $\sigma/128$, comparing the same and adjacent
cells. Read prefixes of these approximations as needed. Double precision
until an interval estimate yields a positive lower bound within a
factor two of the magnitude being measured. Rounding a binary exponent
outward suffices. Each distance costs $\soft(B+h_{ij})$ bits and interval
Horner evaluation of $D_i$ costs $\soft(d(H+e_i))$, since the amplification
from the argument and the operations is $2^{O(H)}$. These estimates also
justify the resultant calculations for $D$ and $Q'$ in Section~\ref{sec:minors}.
The global accuracy is sufficient throughout, but reading it afresh in
each scalar product would be too costly.

\subsection{Correlations modulo Gaussian integers}\label{sec:corr}
Let $T$ be the identity or an integral row map of height $O(B)$, with $r$
rows. Suppose positive powers of two $c_i$ are given with
$c_i\ge\|w_i\|_2$. In particular $\Log(1/c_i)\le e_i+O(B)$.
At a working scale $L\ge H$, put $b_i=w_i/c_i$. For a set $I$ of $l$
indices we want moments
\begin{equation}\label{eq:corr}
 y_t=2^{-aL}\sum_{i\in I}\lambda_i^t b_i,\quad
 T y_t=\sum_{j=0}^{d-1}(T w_j^{\rm coeff})\,u_{j+t},\quad
 u_v=2^{-aL}\sum_{i\in I}\lambda_i^v/c_i ,
\end{equation}
where $w_j^{\rm coeff}=[x^j]w(x)$, and $a$ is a sufficiently large
fixed integer. Use $0\le t<l$ unless extra moments are requested, always
$t=O(d)$. The moments $T y_t$ have norm less than $1/8$ for large enough
$a$. The scalars $u_v$ may have enormous integer parts. Integrality of
$T w_j^{\rm coeff}$ allows reduction of the scalars modulo $\Zii$
before forming the product. Center the two coordinates of each output.

For any prescribed fixed $C$ the absolute errors can be made at most
$2^{-CL}$ using $O(L+e_i)$ bits for scalar powers and $O(L)$ bits for the
remaining products. Indeed propagation in forming $O(d)$ powers costs
$O(H)$ guard bits by the root bound. Division by $c_i$ costs at most
$e_i+O(B)$ further bits. Keep a sufficiently large constant times $L$
fractional bits modulo $\Zii$, taking account of $O(H)$ bits of
coefficient growth and the lengths of the sums. Products after clearing
dyadic denominators are exact. Scalar work is
$\soft(d\sum_{i\ {\rm used}}(L+e_i))$ per column. For $L=P$ and $T=I$
it sums to $\soft(n^2P)$ using \eqref{eq:agg} and $\sum_q kd\le n$.

\subsection{Partitioning the roots and inverting the moments}\label{sec:colors}

Write $M=L/H$. For $h_i\le L$ one set suffices. For each dyadic
$R=1,2,4,\ldots$ take the indices with $RL<h_i\le2RL$. A class has
$m'=O(d/(RM))$ indices by \eqref{eq:agg}. Use singletons if $R^2M>d$.
Otherwise put $l_0=\lceil d/(R^2M)\rceil$. We partition the class into
$O(R)$ sets of size $O(l_0)$ with within-set sums of $h_{ij}$ at most $O(L)$.

Give every pair weight $1+\lceil l_0 h_{ij}/L\rceil$. Each vertex has
weighted degree at most $C_0 Rl_0$ for a fixed $C_0$. If $m'\le R$ use
singletons. Otherwise start with $R$ colors. Whenever a vertex has
weight greater than $2C_0l_0$ to its own color, move it to one with
weight at most $C_0l_0$, which exists by averaging. The sum of weights
of monochromatic edges drops by at least $C_0l_0$ per move and starts at
$O(m'Rl_0)$. Maintaining the sums for each vertex and color gives
$O((m')^2R)$ word operations including initialization. The two terms of
the pair weight give the two desired bounds. The work fits the budget
even summed over all columns and logarithmically many classes.

\lead{Inverting the moments}
Put $l=|I|$ and $f(x)=\prod_{i\in I}(x-\lambda_i)$.
For each coordinate form
\[
 N(x)=\left[f(x)\sum_{t=0}^{l-1} (T y_t) x^{-1-t}\right]_{\ge0},
 \qquad T b_i=2^{aL} N(\lambda_i)/f'(\lambda_i)
\]
coordinatewise. The identity follows by expanding
$\sum_{i\in I} 2^{-aL} T b_i/(x-\lambda_i)$ at infinity. Now
$|f'(\lambda_i)|\ge 2^{-O(L)}$. Coefficients of every subproduct have
magnitude $2^{O(H)}$. Use a balanced product tree on dyadic root prefixes,
convolution for $N$, and approximate multipoint evaluation \cite[Theorem~9]{KS}.
At each level rounding errors grow by at most the norms of the sibling
polynomials times polynomial factors. Along a path the sibling degrees sum
to at most $l$, so $O(L)$ bits suffice with a large constant for the coefficients.
When \cite{KS} needs additional logarithmic guard factors, apply it to these
rounded dyadic polynomials and points, supplying exact zero tails.
The perturbation from the original coefficients and points is bounded
separately by $2^{O(L)}$ times their absolute errors, including division,
by the derivative lower bound. The scalar
cost per coordinate is $\soft(lL)$.
The conclusion holds with any fixed constant in the target exponent by
increasing the working precision constant. It applies equally to full and
projected moments.

\subsection{Cost of the blocked products}\label{sec:blocking}

The low-weight set can be handled by ordinary convolution in $\soft(rdL)$
bit operations. In a dyadic class put $x=\lceil d/l_0\rceil$, with $l_0=1$
in the singleton regime. Reverse the $l_0$ coefficients of each block
of $Tw$, padding the last block. For block $b$ and a color $I$ use the
window starting at $u_{b l_0}$ of length $l_0+l-1$, zero-padding if needed.
In the sum of the polynomial products the coefficient $l_0-1+t$ gives
$T y_t$. This is an $r\times x$ by $x\times w_0$ product of length
$O(l_0)$ with one output column per nonempty color. Its width satisfies
\[
 w_0=O(R),\qquad w_0=O(\sqrt{x/M}).
\]
Indeed $x=\Theta(R^2 M)$ outside the singleton regime, while in that
regime $x=d$ and $w_0=m'=O(d/(RM))$. Whenever
$\log_r w_0+\log_x w_0$ is bounded below one by a fixed margin,
the permuted form of \eqref{eq:thin} gives $\soft(r x l_0 L)=\soft(rdL)$
bit operations. For bounded $x$ the same bound follows directly.

Two applications will be needed. For $r=n$, $L=P$, any $x\le n^{.98}$
gives a sum at most $.49+.5+o(1)$ as $x$ grows. For the earlier stages
$r=\Theta(n/s)$ and $L=sH$, where $1\le s\le n^{.52}$ is a power of two.
Writing $\gamma=\log_n s$ and $\xi=\log_n x$, the sum for a nonempty
class with growing $x$ is at most
\[
 \frac{\xi-\gamma}{2}\left(\frac1{1-\gamma}+\frac1{\xi}\right)+o(1)
 \le \min\{1-\gamma/2,(1+\xi)/2\}+o(1).
\]
The first inequality uses $w_0=O(\sqrt{x/s})$. The second follows by
increasing $\xi$ to 1 or decreasing $\gamma$ to zero in the first
expression (when $\xi<\gamma$ the width is bounded). Thus $s\ge n^{.10}$
or $x\le n^{.98}$ suffices, and the class cost is $\soft(ndH)$.

\section{Sparse observations and deterministic normalization}\label{sec:observe}

The bounds in the previous section assume that good upper scales $c_i$
are available. A direct estimate from a single coordinate of
$V\tr w_i=D_i e_j$ can lose $e_i$ bits. We now construct scales $c_i$
with
\begin{equation}\label{eq:targetscale}
             \|w_i\|_2\le c_i\le 2^{O(H)}\|w_i\|_2 .
\end{equation}
The change from $e_i$ to $O(H)$ is essential for the precision term in
the theorem.

\subsection{A sparse row map shared across groups}\label{sec:sparse}

\begin{lemma}\label{lem:obs}
For each dyadic $s\le n^{.52}$ one can construct in $\soft(n^3B)$ bit
operations an integer matrix $T_s$ with $O(n/s)$ rows and $O(n)$
nonzeros of height $O(B)$. For every vector $w$ in an eigenspace with
geometric multiplicity at most $u=\lceil n/s\rceil$ it satisfies
\begin{equation}\label{eq:obs}
        2^{-L_1sH}\|w\|_2\le\|T_s w\|_\infty\le2^{L_1sH}\|w\|_2
\end{equation}
for a fixed $L_1$. The construction also returns the image basis and
the selected rows used below.
\end{lemma}
\begin{proof}
\lead{Controlling the relevant image}With $a_\lambda,k_\lambda$ the algebraic and geometric multiplicities, put
\[
 F=\prod_{a_\lambda\ge u}(x-\lambda),\qquad
 h=\prod_{k_\lambda>u}(x-\lambda)^{\lfloor a_\lambda/u\rfloor}.
\]
Both have degree at most $s$. Use gcds of the square-free multiplicity groups and the known certificate factors. Select independent columns $B_*$ spanning the image of $h(A)$ and a prime $\ell>10n^2$ preserving the ranks of $F(A),h(A)$, the chosen basis minor, and separability of $\rad\chi_A$. The argument in Section~\ref{sec:high} shows that all geometric multiplicities for $F$ are preserved. Other roots have algebraic multiplicity below $u$. If $k_\lambda>u$, the only chains surviving the power at $\lambda$ have length at least $\lfloor a_\lambda/u\rfloor+1$, so fewer than $u$ survive there. Thus the reduced image has at most $u$ invariant factors, and every targeted eigenspace over $\C$ belongs to the original image. Forming the powers and the rank data costs $\soft(n^{\omega+o(1)}sB)$ plus prime selection.

\lead{Dense start}Let $b=\rank B_*$. If $b=0$ there are no target roots and this stage is unnecessary. In a companion decomposition of the restricted operator modulo $\ell$, select coordinate row starts for successive chunks of at most $s$ positions per block. Pull them back to ambient rows, as in Lemma~\ref{lem:transfer}. This gives $r\le b/s+u$ probes so that the selected slots of their stack on $B_*$ form a nonsingular matrix $M$ of order $b$. A probe has $k\le s$ slots. We now sparsify it without losing rank.

If its slots are $I$, a replacement $v$ preserves invertibility exactly when
\[
       M'_I M^{-1}[:,I]\quad\text{is nonsingular},\qquad
       M'_I=[v A^j B_*]_{0\le j<k}.
\]
This is a size-$k$ linear pencil in the coordinates of $v$. Start with the known good row in one group of coordinates. Bisect live groups, keeping inherited weights. When more than $k$ groups remain, pick $k+1$ of them with distinct nonzero field labels $c_i$. Multiply these weights by $1-z/c_i$, leaving the others unchanged. The determinant is nonzero at zero and has degree at most $k$. One of the $k+1$ choices $z=c_i$ works and removes a group. Iterate until at most $k$ groups survive, then bisect again. After $O(\log n)$ rounds the row has at most $k$ nonzeros.

\lead{Updating the inverse}Recomputing the entire inverse after each row change would be too expensive. Use a balanced binary tree on the probes. At a node with $z$ slots $I$ maintain the vertically stacked arrays
\[
          D_I=[A^j B_* M^{-1}[:,I]]_{0\le j<s}.
\]
At the root these use $\soft(sn^\omega)$ field operations. Recurse first on the left slots $L$. For the modified left rows compute
\[
 K=M'_L M^{-1}[:,L],\qquad C=M'_L M^{-1}[:,R]
\]
from the original arrays at the node, where $R$ denotes the right slots. Because the new rows use at most $s$ entries each, this costs $O(sz^2)$. Inverting the row change, which is identity outside $L$, shows that the correct data for the right recursion are
\[
                       D'_R=D_R-D_L K^{-1} C .
\]
This costs $\soft(sn z^{\omega-1})$ by square tiles. Total orders at any depth sum to $b\le n$.

At a leaf the coordinate matrices of the pencil are available directly from $D_I$. Regrouping costs $\soft(n k^2)$. In each round there are at most $k$ eliminations. Sum the weighted matrices once per elimination, then test the affine pencil at $k+1$ values. This costs $\soft(k^{\omega+2})$ per leaf over all rounds. As $\sum k=b$ and $\max k\le s$, total field work is
\[
           \soft(sn^\omega+n^2s+n s^{\omega+1}).
\]
Even at $s\le n^{.52}$ each exponent is below three. The integer lift $T_s$ has $O(n)$ nonzeros of $O(B)$ bits and $O(n/s)$ rows. Pad by zero rows up to a fixed multiple of $n/s$ for product bounds. For $s=1$ simply use the identity.

\lead{Quantitative estimate}Write $R_s=[T_s A^j]_{0\le j<s}$ vertically, and let $\pi$ select the retained slots. One can form $R_s$ over the integers by doubling the iterates of $T_s\tr$ under $A\tr$ in $\soft(n^\omega sB)$ bit operations. The iterates have $O(n)$ columns in total and height $O(sB)$. The matrix $\pi R_s B_*$ is nonsingular over $\Q$ by the modular test. Its entries have $O(sB)$ bits. For the lower bound use
\[
 w=B_*(\pi R_s B_*)^{-1}\pi R_sw,\qquad
 R_s w=[\lambda^j T_s w]_{0\le j<s}.
\]
Here $w$ belongs to the complexified image of $B_*$ since $h(\lambda)\ne0$.
Cramer's rule gives the lower estimate in \eqref{eq:obs} because the
absolute determinant of $\pi R_s B_*$ is at least 1. The upper estimate
is immediate from the height of the row map.
\end{proof}

\subsection{A test for an individual trial scale}\label{sec:single}

For index $i$ with $e_i$ or $h_i$ above $n^{.52}H$, we use a special
test. There are $O(d/n^{.52})=O(d^{.48})$ such indices in a group.
For a trial scale $c\ge |D_i|$, distinguish the scaled vector $y$ from
its residue $\bar y$ by writing
\[
 y=2^{-a_1H}w_i/c\in\C^n,\qquad \bar y=y+\Zii^n\in\C^n/\Zii^n.
\]
Approximate $\bar y$ by a centered dyadic vector $\widetilde y$ satisfying
$\min_{z\in\Zii^n}\|y-z-\widetilde y\|_\infty\le 2^{-CH}$.
Take $a_0$ large enough for the height bounds below, $a_1>a_0+3$,
and $C>a_1+3$. The test passes if
$\|\widetilde y\|_\infty\le2^{-a_0H}$. When $\|w_i\|_2\le c$,
the bound $\|y\|_\infty\le2^{-a_1H}$ guarantees a pass.

Conversely, a pass gives $y=z+u$ for some $z\in\Zii^n$ with
$\|u\|_\infty\le 2^{-a_0H}+2^{-CH}\le2^{1-a_0H}$.
The eigenvector equation and \eqref{eq:cert} apply to the unreduced
vector $y$. Thus $q(A)y=0$ and
$\|V\tr A^j y\|_\infty\le2^{-a_1H+O(H)}$ for $0\le j<d$,
using $|D_i|/c\le1$. The integral matrices $q(A)$ and $V\tr A^j$ have
entries bounded by $2^{O(H)}$. Substituting $z=y-u$ shows that every
entry of $q(A)z$ and $V\tr A^j z$ has modulus less than one. Each is a
Gaussian integer and hence zero.
Since $q$ is square-free, decompose $z$ into the direct sum of the
eigenspaces for all roots of $q$. The Vandermonde matrix is invertible,
so $V\tr$ kills each component. It is injective there by
\eqref{eq:cert}. Thus $z=0$. Every pass proves $\|w_i\|_2\le 2^{C_1H}c$
for an explicit fixed $C_1$. Using the full polynomial $q$ in this argument
ensures the integrality of $q(A)$ even for a single nonrational root.

Start a binary search on integer exponents. The lower scale is a dyadic
power between $|D_i|$ and $4|D_i|$, obtained by outward rounding. The
upper scale is the larger of the lower scale and a dyadic bound
$2^{C_2H}$ for all norms. Keep the passing upper endpoint and either
a failing lower endpoint or the original lower endpoint. Stop when the
exponents differ by at most $H$. The lower scale is then at most
$2^{O(B)}\|w_i\|_2$ by \eqref{eq:agg} or by failure. Inflating the
upper scale by $2^{C_1H}$ gives \eqref{eq:targetscale}. Monotonicity
of the test is unnecessary.

Each round uses \eqref{eq:corr} modulo Gaussian integers with singleton
sets and $T=I_n$. The actual unreduced vector may be large, which is why
we proved the test. For the product of dimensions $(n,d,O(d^{.48}))$
the logarithmic sum is at most $.96+o(1)$ for growing $d$.
The scalar powers use $O(H+e_i)$ bits. Including all rounds this costs
$\soft(ndH)$ per column, by \eqref{eq:agg}.

\subsection{Successive improvement of upper bounds}\label{sec:activate}

For all remaining indices use descending dyadic $s$, starting at the
largest power of two at most $\min(d,n^{.52})$ and ending at 1.
At stage $s$ activate the roots with $e_i\ge sH$. There are $O(d/s)$
active indices per group. At first activation $e_i=O(sH)$ by the
previous threshold, the removal of large weights, or \eqref{eq:agg}
at the initial level. An initial uniform norm bound works within
$2^{O(sH)}$. Indices never activated keep the uniform bound and already
satisfy \eqref{eq:targetscale}. At each stage $d\ge s$ implies $k\le n/s$,
so Lemma~\ref{lem:obs} applies.

Suppose the scale satisfies $\|w(\lambda_i)\|\le c_i\le 2^{\kappa sH}\|w(\lambda_i)\|$. At stage $s$ approximate
\[
 v_i=\|T_s w(\lambda_i)/c_i\|_\infty
\]
to absolute error $2^{-(L_1+\kappa+5)sH}$. Equation \eqref{eq:obs} gives $v_i\ge 2^{-(L_1+\kappa)sH}$, allowing a certified $U_i\in[v_i,2v_i]$. The next power of two above $2^{L_1sH}c_i U_i$ is an upper scale with ratio at most $4\cdot 2^{2L_1sH}$. Choose $\kappa\ge4L_1+4$ and large enough for initialization. Thus it works at $s/2$.

The constant $\kappa$ can be chosen after $L_1$ and the initialization
constant, so no precision loss accumulates over the levels.

Apply $T_s$ to the coefficient matrix at cost $\soft(ndH)$ by sparsity.
Use \eqref{eq:corr} at working scale $L=sH$ on the active roots.
The scalar work is $\soft(d[(d/s)sH+\sum_i e_i])=\soft(d^2H)$.
The interpolation costs $\soft(rdL)=\soft(ndH)$.
Section~\ref{sec:blocking} gives the same bound on the products except
possibly when $s<n^{.10}$ and $x>n^{.98}$. The next section removes the
indices that could give such a product before reaching those stages.

\section{Recovering the exceptional moments and completing the proof}\label{sec:final}

\subsection{One higher-precision stage}\label{sec:exceptional}
For groups with $d\ge n^{.98}$ put $s_*$ equal to the largest power of
two at most $n^{.15}$. At stage $s_*$ set aside all remaining roots with
$h_i\ge n^{.48}H$. Include them even if $e_i<s_*H$, in which case the
uniform bound is a valid initial scale at this stage. There are
$O(d/n^{.48})$ such indices per group and hence $O(n^{.52})$
root--column pairs overall. Other groups have $x\le d<n^{.98}$.
In the large groups, at subsequent stages the indices left over have
$R=O(n^{.48}/s)$ in any dyadic class. Consequently
$x=O(R^2s)=O(n^{.96})$ there, including the singleton regime.
This verifies the product bounds needed in Section~\ref{sec:activate}.

For the exceptional indices at $s=s_*$ we already have scales with ratio
at most $2^{\kappa sH}$ before the update. Recover the full vectors
$b_i=w_i/c_i$ at this stage. Use $w_*=\lceil n^{.38}\rceil$ colors and
pair weights $1+\lceil h_{ij}/H\rceil$. The weighted degree is
$O(n^{.52})$ by the removal in Section~\ref{sec:single} and the
population bound. The coloring argument of Section~\ref{sec:colors},
with threshold twice the maximum weighted degree divided by $w_*$,
rounded up, gives
\[
 l=|I|=O(n^{.14}),\qquad
 \sum_{j\in I\setminus\{i\}}h_{ij}=O(n^{.14}H).
\]
Take singletons if there are fewer indices than colors.

Set $H_*=sH$. Compute the projected moments $T_s y_t$ in
\eqref{eq:corr} at $L=H_*$ through $0\le t<l+s-1$.
Use coefficient blocks of length $s$ and windows of length at most
$2s+l$. The product has dimensions $(r,x_*,w_*)$ with
$r=\Theta(n^{.85})$ and $x_*=\lceil d/s\rceil=\Omega(n^{.83})$.
Since $.38/.85+.38/.83<1$, its bit cost per column is
$\soft(r x_*s H_*)=\soft(ndH)$. The number of scalar powers at each
root is $O(d)$. Summing their costs gives
$\soft(n\cdot n^{.52}H_*+\sum_q kd\sum_i e_i)=\soft(n^2H)$.

\subsection{One exact solve per moment}
For every $0\le j<l$ we have
\[
 [T_s y_{j+t}]_{0\le t<s}=R_s y_j,\qquad
 J_*\binom{y_j}{\xi_j}=\binom{\pi R_s y_j}{0},\qquad
 J_*=\begin{pmatrix}\pi R_s&0\\ I_n&-B_*\end{pmatrix}.
\]
The first equality is the eigenvector equation. The second uses
$y_j\in\im B_*$ over $\C$. The selected rows and $B_*$ are from the
proof of Lemma~\ref{lem:obs}. The matrix $J_*$ is nonsingular since
$\pi R_s B_*$ is. Its entries have $O(sB)$ bits, so by Hadamard's
inequality and integrality $\|J_*^{-1}\|\le 2^{O(H_*)}$.
Using centered dyadics on the right therefore loses $O(H_*)$ bits.
Solving for $y_j$ explicitly as part of the system avoids multiplying
a dense basis by a long vector at the end.

\lead{Cost per projected solve}Clear a common dyadic denominator
$2^{O(H_*)}$ on the right. Each resulting integer
entry has $O(H_*)$ bits. Expand the right side as $\sum_{j<b'}v_j 2^{fj}$,
with $f=\lceil sB\rceil$, $b'=O(n)$, and signed digits of $O(f)$ bits.
Solve for the unknown scaled vector and auxiliary variables
\[
     J_* x-\sum_{j<b'} v_j t_j=0,\qquad
     t_0=1,\qquad t_{j+1}-2^f t_j=0\quad(0\le j<b'-1).
\]
This is a nonsingular system of order $O(n)$ with entries of height
$O(sB)$. Split real and imaginary parts. By \cite[Theorem~1.2(3)]{ZW}
each exact rational solve costs $\soft(n^{\omega+o(1)}sB)$.
The numerator and denominator lengths are $O(H_*)$ by Cramer's rule.
Divide by the original dyadic denominator and round.
There are at most two real solves per original moment, hence $\soft(n^{.52})$
in total. The combined cost is at most
$\soft(n^{\omega+.15+.52+o(1)}B)$, strictly below cubic.
The final convolution and evaluation on full coordinates cost
$\soft(n\cdot n^{.52} H_*)$ in the exceptional classes.

Apply the interpolation in Section~\ref{sec:colors} with $T=I_n$ to
the recovered moments. The within-color bound is $O(H_*)$. Taking the
precision constant sufficiently large recovers $b_i$ to any fixed
multiple of $H_*$ bits after the binary point. Its norm is at least
$2^{-\kappa H_*}$. Thus we can determine a power-of-two upper scale
within a factor four of the true norm of $w_i$ and stop the scale
iterations for this index.

\subsection{Final evaluation at unrestricted precision}
We evaluate three disjoint sets of indices. First, consider the exceptional
indices set aside in Section~\ref{sec:exceptional}. If $P\le H_*$,
normalize the recovered vectors immediately, allowing the $\kappa H_*$
guard bits described above. If $P>H_*$, use their new scales and evaluate
these indices separately at $L=P$ with $T=I_n$. The products of
Section~\ref{sec:blocking} suffice. For $x>n^{.98}$ their width is
$O(\sqrt{xH/P})=O(n^{.425})$, strictly within \eqref{eq:thin}.

Second, for the indices treated in Section~\ref{sec:single}, use singleton
products as in the scale searches, this time at $L=P$. Finally, apply the
partition of Section~\ref{sec:colors} at $L=P$ only to the indices outside
both preceding sets. These remaining indices satisfy $d<n^{.98}$ or
$h_i<n^{.48}H$, giving $x\le n^{.98}$ or $x=O(n^{.96}H/P)$ for nonempty
dyadic classes, respectively. All products have the required fixed margin.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:num}]
After scaling, \eqref{eq:targetscale} bounds the norms from below by
$2^{-O(H)}$ for the ordinary final evaluations. For any nonzero $b$ and
$\|\widetilde b-b\|_2\le\|b\|_2/2$,
\[
 \left\|\frac{\widetilde b}{\|\widetilde b\|_2}
             -\frac{b}{\|b\|_2}\right\|_2
 \le 2\frac{\|\widetilde b-b\|_2}{\|b\|_2}.
\]
An extra $O(\log n)$ bits cover conversion from coordinate error to
Euclidean error, norm computation and final rounding. Thus a sufficiently
large constant times $P$ bits suffices, with the preceding exception
already handled at $H_*$. The output can use $p+O(\log n)$ fractional
bits per coordinate. All scale determinations together cost
$\soft(n^2H)$ and all final evaluations cost
$\soft(\sum_q kndP)=\soft(n^2P)$. The observers are constructed once
at each of $O(\log n)$ levels. This proves the proposition.
\end{proof}
Together with the two algebraic assertions already proved, the proposition
completes the proof of Theorem~\ref{thm:main}.

\section{Output-size lower bounds for binary matrices}\label{sec:lower}

We first construct a signed matrix whose powers have large common
divisors. We then embed it in a binary matrix so that the certificate
for a single group of simple roots must contain many large coefficients.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $k$ be the largest power of four with $24k\le n$, and put $d=2k$.
Then $n/48<d\le n/12$. Let $H_k$ be the Sylvester matrix obtained
from $H_1=(1)$ by the recursion
$H_{2j}=\left(\begin{smallmatrix}H_j&H_j\\H_j&-H_j\end{smallmatrix}\right)$.
Thus $H_kH_k\tr=kI_k$. Let $T$ be the superdiagonal companion
of $x^k+1$. The matrix
\[
 C=\begin{pmatrix}0&H_k\\ H_k\tr T&0\end{pmatrix}
\]
has entries in $\{-1,0,1\}$ since $T$ is a signed permutation. By
block elimination,
\[
 \chi_C(x)=\det(x^2I_k-kT)=x^{d}+k^k.
\]
For $s\ge1$ direct multiplication gives
\begin{equation}\label{eq:div}
 C^{2s}=\operatorname{diag}\bigl(k^s T^s,
                   k^{s-1}H_k\tr T^s H_k\bigr).
\end{equation}
In particular $C^{t-1}$ is divisible entrywise by
$k^{\lfloor(t-1)/2\rfloor-1}$ for $t\ge3$.

\lead{Many nonzero coordinates}Choose a binary $3d$-by-$d$ matrix $R$ such that every nonzero
$z\in\F_2^d$ has $\operatorname{wt}(Rz)\ge d/4$ over $\F_2$.
For independent uniform binary entries and fixed $z\ne0$, the weight
$X$ is binomial with parameters $3d,1/2$. Thus
$\mathbb E(3^{-X})=(2/3)^{3d}$. Markov's inequality and a union bound
give failure probability at most
\[
 2^d\,3^{d/4}(2/3)^{3d}
   =\bigl(16\cdot 3^{1/4}/27\bigr)^d<1.
\]
Fix a successful $R$. For every nonzero integer vector $z$, divide
out its largest common power of two before reducing modulo two.
It follows that $Rz$ over the integers has at least $d/4$ nonzero
entries. This argument can be applied to each vector separately.

\lead{A binary embedding}Write
\[
 S=\begin{pmatrix}C&0\\ R&0\end{pmatrix},\qquad
 S=S_+-S_-,\qquad |S|=S_++S_-,
\]
where $S_+$ and $S_-$ are the entrywise positive and negative parts.
Both are binary matrices of order $4d$. For any integer $m\ge1$, set
\[
 A=m\left(
 \begin{pmatrix}S_+&S_-\\S_-&S_+\end{pmatrix}
 \oplus |S|\oplus 0_{n-12d}
 \right).
\]
Then $A\in\{0,m\}^{n\times n}$ and $B=\Theta(\log n+\log(1+m))$.
Over $\Q$ the first block acts as $mS$ on vectors $(v,-v)$ and as
$m|S|$ on vectors $(v,v)$. Consequently $A$ is similar to
$mS\oplus m|S|\oplus m|S|\oplus 0_{n-12d}$. The nonzero roots of
$\chi_{mS}$ are the roots of
\[
 q(x)=x^d+(m\sqrt{k})^d.
\]
This polynomial is irreducible over $\Q$ because $\sqrt k$ is an
integer and $x^d+1$ is irreducible for $d$ a power of two, by Eisenstein
at $2$ after translation by $1$. All its roots are simple and nonreal.
The matrix $|C|$ has off-diagonal blocks equal to the all-ones matrix
and zero diagonal blocks. Hence the spectrum of $m|S|$ is contained in
$\{0,mk,-mk\}$. Every eigenvalue outside $q$ has geometric multiplicity
at least two because there are two copies of $m|S|$, including at zero.
Irreducibility prevents splitting $q$ into several groups over $\Q$.
Since its roots have nullity one, the constant-nullity condition in
Definition~\ref{def:cert} prevents merging them with any other roots.
Thus $q$ itself must occur in every certificate family.

\lead{Forced coefficient sizes}At a root of $q$ every eigenvector has
the form $(v,-v,0,0)$ in the displayed block coordinates, omitting empty
blocks. Take the first $4d$ entries of the certificate column and write
the resulting nonzero integral vector as $w(x)=\sum_{j<d}v_jx^j$.
The polynomial vector $(xI-mS)w$ vanishes at all $d$ distinct roots
of $q$, so $(xI-mS)w\equiv0\pmod q$. Comparing coefficients gives
\[
 v_{d-1-t}=(mS)^t v_{d-1}\quad(0\le t<d),\qquad
 mS v_0=-(m\sqrt{k})^d v_{d-1}.
\]
The first $d$ entries $u$ of $v_{d-1}$ cannot all vanish. Otherwise
$S v_{d-1}=0$, and both identities together force $w=0$.

For $d/2\le t<d$ the next $3d$ coordinates of $v_{d-1-t}$ are
$m^t R C^{t-1}u$. Since $C$ is nonsingular, at least $d/4$ of these
integers are nonzero for each such $t$. Each nonzero entry is divisible by
$m^t k^{\lfloor(t-1)/2\rfloor-1}$ by \eqref{eq:div}.
The $d/2$ choices of $t$ give distinct coefficient positions. Thus at least
$d^2/8$ separately written integers require
$\Omega(d(\log(1+m)+\log d))=\Omega(nB)$ bits each for large $n$.
This yields $\Omega(n^3 B)$ bits for $W$ alone. The $d$ simple roots
already require $nd$ numerical coordinates, giving the additional
$\Omega(n^2p)$ bits under the fixed-width convention.
\end{proof}

The probabilistic choice of $R$ proves existence of worst-case inputs.
The algorithm in Theorem~\ref{thm:main} is deterministic. Taking $m=1$
already forces $\Omega(n^3\log n)$ bits for the explicit integral
coefficients on binary input. The argument depends on the power basis
and, for the combined bound, the fixed-width numerical representation.

\section{Further questions}
The two restrictions on the output point to different questions. Can
one improve the $n^3B$ term for numerical eigenvectors when high-degree
coefficient arrays need never be written? Can one compute Jordan chains
and a forward approximation to the inverse similarity with comparable
bit complexity? The second question requires additional control of
conditioning. A separate algebraic question is whether the expansion
in Proposition~\ref{prop:bal} extends to arbitrary integer starting
columns of height $O(H)$ annihilated by $Q(A)$. Our use of the small
right side in \eqref{eq:data} is specific to the completion.

\appendix

\section{Simultaneous refinement of labelled roots}\label{sec:roots}

This appendix gives the root routine used in the exact and numerical
stages. It uses subdivision, a short sum on a circle, and simultaneous
Newton iteration. We give the argument to specify the dependence on
very large requested precision.
\begin{lemma}\label{lem:roots}
For a list of square-free monic divisors of $\chi_A$ of total degree
$O(n)$, all roots can be isolated and refined to absolute error $2^{-L}$
in $\soft(n^2 H+n L)$ bit operations for $L\ge nH$.
\end{lemma}
\begin{proof}
\lead{Isolate}Let $g$ be a square-free monic divisor of $\chi_A$. For degree one
the root is explicit. Otherwise Becker et al.\ \cite[Algorithm~6 and Corollary~6]{BSSY}
isolate all its roots in $\soft(d^3+d^2H)$ bit operations with $d=\deg g$. Each returned disk of
radius $r$ centered at $c$ contains one root $\lambda$, and its double contains
that same root alone. Use the separation bound
$s=2^{-C_0nH}$ from Section~\ref{sec:moments}. Choose $C_0$ large enough that separation and $|g'(\lambda)|$ are both at least $\sqrt s$ by the inverse-gap log sum. This avoids raising a separation estimate to the degree. Skip further refinement of a disk if $r\le 2^{-L}s/(10^4 n)$, since its center suffices.

\lead{Enter the Newton region}Otherwise put $R=3r/2$ and
$w_\mu=(\mu-c)/R$ for each root. Then $|w_\lambda|\le 2/3$ and
$|w_\mu|\ge4/3$ for $\mu\ne\lambda$. For $m\ge 2$, partial fractions give
\[
 \frac1m\sum_{\zeta^m=1}R\zeta^2
       \frac{g'(c+R\zeta)}{g(c+R\zeta)}
 =\sum_{\mu}\frac{w_\mu}{1-w_\mu^m}.
\]
Indeed, average $\zeta^2/(\zeta-w)$ over the roots of unity. For
$m=O(\log(2n))$ with a sufficiently large constant the sum differs from
$w_\lambda$ by less than $1/(10^4 n)$, by geometric decay. In fact the error is at most
\[
  \frac{(2/3)^{m+1}}{1-(2/3)^m}
   +(n-1)\frac{(3/4)^{m-1}}{1-(3/4)^m}.
\] Scaling and translating
gives an initial error at most $\sigma_\lambda/(1000n)$, including rounding,
where $\sigma_\lambda=\min_{\mu\ne\lambda}|\mu-\lambda|\ge r$.

\lead{Bit costs}On the circle $|z-\lambda|\ge r/2$ and
$|z-\mu|\ge|\lambda-\mu|/6$ for the other roots. Thus
$|g(z)|\ge (r/2)6^{-n}|g'(\lambda)|\ge2^{-O(L+nH)}$. The centers and radii
are bounded by $2^{O(B)}$, as $r\le\sigma_\lambda$.
The values of $g$ and its first two derivatives are bounded by $2^{O(H)}$ there.
Hence $O(L+nH)$ bits suffice, including guard bits for division and sample
locations. Take $m$ a power of two and use half-angle square roots to generate
the sample points. For each of the $m$ angles, batch the evaluations across all disks. By \cite[Theorem~9]{KS} the total cost is $\soft(nL+n^2H)$.

For $|z-\lambda|=u\le\sigma_\lambda/(100n)$, the logarithmic derivative
gives Newton error at most $4nu^2/\sigma_\lambda$. In this region
$|g'(z)|\ge |g'(\lambda)|/2$ by the product formula. Round each step to error
at most $2^{-L}s/(10^4n)$, so $O(\log(L+nH))$ simultaneous steps suffice
by quadratic convergence down to that floor. The same precision and soft cost
apply.  For a list of factors, use the local degree $d$
in the cost of each multipoint evaluation, obtaining $\soft(dL)$ per
factor. The estimates of separation and derivative at the beginning of
the proof follow from the discriminant argument in \eqref{eq:agg} and
do not require refined roots as inputs. Their use is therefore noncircular.
\end{proof}

\section{A Las Vegas alternative for balanced groups}\label{sec:random}

One can avoid the deterministic selection and simultaneous multipliers in
Sections~\ref{sec:balanced}--\ref{sec:recover} by randomizing the
completion. The numerical stage and all other exact groups can be left
unchanged. Here we give this variant since its way of dealing with
denominators is different.

\begin{proposition}\label{prop:random}
Given the verified multiplicity groups satisfying \eqref{eq:balance},
a Las Vegas algorithm computes polynomial certificates of the heights
in Theorem~\ref{thm:main} in expected $\soft(n^3B)$ bit operations.
The variant does not require the auxiliary result of \cite{QS}.
\end{proposition}

Keep $A_*$ and the dummy channels from Section~\ref{sec:complete}.
In this appendix write $\matAhat=A_*$ and use $\uu,\vv$ for the new
channels. Fill their original $n$ rows independently with uniform
integers in $[0,M)$, $M=(2nB)^{30}$. Recompute $C,D,G$ as in
\eqref{eq:data} with these channels and denote the resulting $W$ by
$\widehat W$. Require $(D,Q)=1$ by an exact gcd, retrying on failure.
At any target root the determinant of the updated matrix is a nonzero
polynomial of total degree at most $2N$ in the sampled entries. The
completion of Section~\ref{sec:complete} witnesses nonvanishing.
The union bound and the polynomial identity bound give failure
probability at most $2Ng/M$. After this test the identities in
\eqref{eq:data} hold. Only the original $n$ rows of the probes are random.
The diagonal scaling and all height bounds carry over since $\log M=O(B)$.

\subsection{Integral descent and local generation}
All polynomial equalities in this subsection are in $\RR_\Q$. Congruence
modulo $\RR$ means coefficientwise equality modulo the integers.
Take $r=\lceil 40\log_2(2nB)\rceil$ and an independent random
$K\times r$ integer matrix $J$ with entries uniform in $[0,M)$. Put $F=YJ$.
The central relation to be found and certified is
\begin{equation}\label{eq:randrel}
     \alpha Y=F h+L,\qquad
     h\in\RR^{r\times K},\qquad L\in\RR^{N\times K}.
\end{equation}
We need only $h$ and small modular residues of $L$. We first show
why \eqref{eq:randrel} exists with high probability. The algorithm itself will use
only integer and polynomial arithmetic.

\lead{Integral descent}Factor $Q$ conceptually into its distinct
monic irreducible factors over $\Q$. For a root $\lambda$ from each
factor, take the ring of integers $\OO_\lambda$ of $\Q(\lambda)$.
Inside $\RR_\Q$ let $\OO=\prod_\lambda\OO_\lambda$, using this choice
of one root per factor. Then
\begin{equation}\label{eq:desc}
                         Q'\OO\subseteq\RR .
\end{equation}
Indeed for $z\in\OO$ take all its conjugate values $z_\mu$ at the
roots of $Q$. The polynomial $\sum_\mu z_\mu Q(x)/(x-\mu)$ has
algebraic-integer coefficients fixed by every Galois automorphism.
They are rational integers. Evaluation gives $Q'(\mu)z_\mu$.

\lead{Local condition}At a representative root put
\[
 E_\lambda=\ker(\lambda I-\matAhat)\cap\OO_\lambda^N.
\]
This is a saturated module. After localization at a nonzero prime
ideal it is a direct summand of rank $K$, since the local ring is a
discrete valuation ring and the quotient is torsion-free. Suppose
\begin{equation}\label{eq:local}
         \vv\tr E_\lambda+J\OO_\lambda^r=\OO_\lambda^K .
\end{equation}
For each coordinate vector $e_j$ write $e_j=\vv\tr z+J\theta$ with
$z\in E_\lambda$ and $\theta$ integral. Then
$Y(\lambda)e_j-F(\lambda)\theta=z$. Combining these relations over
the factors gives $Y-F\Theta$ with entries in $\OO$ for an integral
$\Theta$ over $\OO$. Set $h=\alpha\Theta$ and apply \eqref{eq:desc} to both
$\Theta$ and $Y-F\Theta$. This proves \eqref{eq:randrel}. The multiplier occurs on
$Y$, and the assertion makes no assumption that the order $\RR$
is integrally closed.

It suffices for \eqref{eq:local} to hold after reduction at every nonzero prime
ideal, using the reductions of the saturated modules. Indeed a nonzero
finitely generated cokernel would have a nonzero fiber at some maximal
ideal, by localization and Nakayama's lemma.

\subsection{A bound uniform over prime ideals}
Fix a representative $\lambda$ of degree $d$ and nullity $k$ in $A$.
The active dummy blocks contribute their full coordinate directions
$e_{k+1},\ldots,e_K$ under $\vv\tr$. Their integral eigenvectors start
with 1. Inactive blocks have zero kernel in the number field. Thus
\eqref{eq:local} is just surjectivity of the first $k$ random rows on
\[
       (\ker(\lambda I-A)\cap\OO_\lambda^n)\oplus\OO_\lambda^r,
\]
where each row consists of one original probe column transposed and a
row of $J$. The entries are independent uniform integers in $[0,M)$,
$M=(2nB)^{30}$. The same probes may be reused across roots.

\lead{Expose the rows in order}Condition on the first $i-1$ rows
having full rank on this module at every prime. Their joint kernel in
the module is saturated and locally a direct summand of rank
$b=k+r-i+1\ge r+1$. Its reduction is the full kernel of the preceding
row restrictions on the reduced module. We need the new row to be
nonzero on it at all primes. Stack the rows of $[\lambda I-A,0]$
and those $i-1$ rows over the number field. The stack has rank
$n+r-b$. Choose a nonzero minor $\Delta$ of this order, with $b$ free
column indices. The absolute norm of $\Delta$ is a nonzero integer
of bit length $O(d(n+r)B)$ by determinant expansion over all conjugates.

At each ideal dividing $\Delta$ the saturated residual space still has
dimension $b$ in the ambient residue space. Some $b$ coordinates are
free on it. Conditional on the others, the new row must satisfy $b$
specified residues to vanish there. Each costs at most $1/p_0+1/M\le3/4$
in probability for rational characteristic $p_0$. Sum over at most
$\log_2|\operatorname{Norm}\Delta|$ such ideals.

\lead{All other ideals}Cramer's rule supplies $b$ integral kernel
vectors with free-coordinate submatrix $\Delta I_b$. They span locally
away from $\Delta$. Expose the new row off the free coordinates and
on the first free coordinate. Its pairing with the first vector is
$\Delta x_1+a$. It is zero in the number field with probability at most
$1/M$. Otherwise every remaining bad ideal divides this nonzero pairing.
Its norm again has $O(d(n+r)B)$ bits. For each candidate ideal the
remaining $b-1$ coordinates are independent, costing at most
$(3/4)^{b-1}$ in probability. The list was fixed before exposing them. A specified residue in an extension field has either no lift from the rational prime field or exactly one, which justifies the same bound for every residue degree.

The conditional failure probability per step is therefore at most
$1/M+O(d(n+r)B)(3/4)^r$. Summing over rows, factors and groups gives
$o(1)$ with the stated choices. Constants can be enlarged for bounded
sizes. No enumeration of prime ideals, computation of integer rings or
factorization of $Q$ is used in the algorithm.

\subsection{Certifying all integral relations at once}
\lead{Leading coefficients}For $z\in\Q^N$ let $\mathcal T(z)=\Delta Q(x,C)z$.
It has leading coefficient $z$ in degree $g-1$. Put $Z=-G^{-1}\uu$.
Then $Y=\mathcal T(Z)$ columnwise. Since $(xI-C)Y=\uu$ in $\RR_\Q$,
\[
       a(x)Y\equiv \mathcal T(a(C)Z)\pmod{\RR^{N\times K}}
       \qquad(a\in\Z[x]).
\]
Indeed $a(x)I-a(C)$ is an integral polynomial matrix times $xI-C$.
The criterion for $\mathcal T(z)$ to be integral is exactly $z\in\Z^N$, by
its leading coefficient. Consequently \eqref{eq:randrel} is equivalent to a single
integer membership problem. With
\[
 B_1=[\uu J,C\uu J,\ldots,C^{g-1}\uu J],\qquad B_2=\alpha(C)\uu ,
\]
the stacked coefficients $h_*$ must satisfy
\begin{equation}\label{eq:randint}
                       B_2-B_1 h_*\in G\Z^{N\times K}.
\end{equation}
All entries of $G,B_1,B_2$ have $O(gB)$ bits by Section~\ref{sec:complete}.
Their formation fits $\soft(n^\omega gB)$ by doubling. In particular
there are only $rg+K=\soft(n)$ columns in $[B_1,B_2]$.

\lead{Hermite computation}Set $a=rg+K$ and compute the upper triangular
column Hermite form of the nonsingular matrix
\[
                  \begin{pmatrix}0&I_a\\G&B_1\ \ B_2\end{pmatrix}.
\]
Use row Hermite form on the transpose with coordinates reversed, then transpose back and reverse both axes. For the resulting upper triangular form $H_c$ we have $0\le (H_c)_{ij}<(H_c)_{ii}$ for $i<j$.
The columns with zero bottom part give exactly the upper left $a\times a$
triangular basis of the relation module
$\{(u,v):B_1u+B_2v\in G\Z^N\}$. This follows because the last $N$
columns have invertible lower block. Projection to $v$ is surjective
iff the last $K$ diagonal entries of this triangular basis are all 1.
Require this test. The last $K$ basis columns have $v=I_K$ and the
negatives of their first $rg$ entries give $h_*$. This certifies \eqref{eq:randint}
even if the sufficient local condition fails.
The cost by \cite[Theorem~1.2]{ZW} is $\soft(n^{\omega+o(1)}gB)$.

\lead{Short representatives}The entries have $O(ngB)=O(gH)$ bits by
the Hermite determinant bound, since the absolute determinant is $|\det G|$. Replace each $h_{ij}$ by
$h_{ij}-D\lfloor D^{-1}h_{ij}\rceil$ in $\RR_\Q$, rounding the power
basis coefficients. This preserves \eqref{eq:randrel} because $DF$ is integral.
In fact the new $h_{ij}$ equals $D$ times the coefficientwise rounding error in $D^{-1}h_{ij}$, so the new $h$ has height $O(H)$ by monic reduction.
With this $h$ let $L=\alpha Y-Fh$. No $O(H)$ bound on $L$ is assumed.
Never expand $L$, even on a failing trial. Use only its residue as in the centering calculation.
Compute $D^{-1}$ once from its $g$-dimensional multiplication matrix
over $\Q$ using \cite{ZW}. Cramer's rule gives a common denominator and
numerators of $O(gH)$ bits. The $rK$ convolutions, reductions and
roundings take $\soft(rKg^2H)$, within the bound.

\subsection{Centering and recovery}
\lead{Two precision levels}Choose a small prime not dividing $\det G$,
tested exactly. The same prime also avoids the determinant of
multiplication by $D$ modulo $Q$, by the resultant identity
$|\operatorname{Res}(Q,\chi_C)|=|\det G|$. Use powers of it throughout. By \cite[Lemma~4.2]{ZW}, an
inverse query with $b$ right-hand sides and $v$ bits costs
$\soft(n^{\omega+o(1)}u)$ for $u=O(gB)$ sufficiently large,
$v\ge u$ and $bv=O(Nu)$. Take $u\ge\htb(G)+\lceil\log_2(2N)\rceil$ large enough for the short input data and the prime. In each query take $v$ to be the maximum of $u$ and the bit length of its modulus. Apply \eqref{eq:data} as follows.
\begin{enumerate}
 \item For each column of $J$, use the $g$ columns of the coefficient
 array of $T J$ for that column. Query at $v=\Theta(H)$
 bits. Since $gH=n(gB)$, this fits. Multiply by $D$ modulo $Q$
 and center at a modulus above twice the coefficient bound to obtain
 $DF=\widehat W J$ exactly.
 \item For the entire array of $Kg=O(n)$ columns use a modulus $t$
 of $\Theta(gB)$ bits as chosen in the smallness test. This gives $Y\bmod t$.
 Compute $L\bmod t=\alpha(Y\bmod t)-((Y\bmod t)J)(h\bmod t)\bmod t$. This uses only modular operations on the reduced representatives.
\end{enumerate}
All modular rational operations here are well defined by \eqref{eq:data}. Write
$L_0$ for coefficient representatives of $L\bmod t$. In $\RR_\Q$ modulo
the additive subgroup $\RR$,
\begin{equation}\label{eq:randrec}
            \frac{\alpha Y}{t}
       \equiv \frac{L_0}{t} +(DF)\,h\,\frac{D^{-1}}{t}.
\end{equation}
Thus only one scalar polynomial fraction needs to be approximated
before multiplying out all columns.

\lead{Precision and cost}Compute $D^{-1}/t$ exactly as a single
polynomial with rational coefficients, then reduce coefficients modulo
one and round them to $cH$ fractional bits. This reduction is legitimate
since $DF,h$ are integral and $Q$ is monic integral. Compute the
products with these dyadics exactly, reduce by $Q$, add a rounded
$L_0/t$ and center coefficientwise. For every fixed $c_1$ one can choose
$c$ so the error modulo integers is $\le2^{-c_1H}$. Indeed $DF,h$ have
height $O(H)$ and the norm of monic reduction on degree at most $3g$
is $2^{O(gB)}$ by the reverse-series bound of Section~\ref{sec:primes}. Summing over
$r$ terms costs just $\log r=O(B)$ guard bits.

There are $O(NKr)$ scalar polynomial products of length $O(g)$ at
$O(H)$ bits. The total expansion cost is $\soft(nKgH)=\soft(n^2H)$.
Computing the one rational inverse, even by CRT on its multiplication
matrix at $O(gH)$ bits, fits $\soft(g^{\omega+1}H)$. Here
$g\le2n^{.55}$, so both this bound and the inverse-query and Hermite
costs are below $n^3B$ by a fixed power of $n$, up to logarithms.

\lead{A smallness certificate}All norms on polynomial arrays here are
maximum coefficient norms of the degree-$<g$ representatives. Take
\[
  J_0=32(1+N\|C\|_{\max}+\|Q\|_{\max}),\qquad
  S=\alpha Y/t.
\]
Choose $t$ large enough that $\|\alpha\uu/t\|_{\max}<1/8$ and to
meet the success bound below. Require that the centered approximation
$\widetilde S$ from \eqref{eq:randrec} has norm at most $2/J_0$. Write
$S=\widetilde S+E+Z$ with $Z$ integral in the quotient and
$\|E\|_{\max}\le 2^{-c_1H}<1/J_0$. Then
\[
 (xI-C)Z=\alpha\uu/t-(xI-C)(\widetilde S+E)\quad\text{in }\RR_\Q .
\]
The right side has norm below 1. In fact multiplying by $x$ needs
only one leading-coefficient reduction by $Q$. The left side is integral,
so it vanishes. Invertibility gives $Z=0$. This argument proves the
absence of an integer shift on every accepted trial, using only a
coefficient size test. In particular even an exceptionally large $L$ cannot cause false acceptance. Take $c_1$ large enough that multiplying by
$tD$ and reducing by $Q$ leaves error below $1/4$. Rounding gives
$\alpha\widehat W$ exactly. Use remainder trees to extract the
separate $q_k$ and the restricted certificates in Section~\ref{sec:complete}.
This costs $\soft(nKgH)$.

\lead{Why the test passes}At a root $\lambda$ take an orthonormal column
basis $E_\lambda$ of the original eigenspace. In the square matrix
$V_k\tr E_\lambda$, condition on all but one row and take a unit vector
annihilated by the others. Its image under $E_\lambda$ has a coordinate
of modulus at least $1/\sqrt n$. With probability at least $1-1/M$
the remaining row pairs with it to modulus at least $1/(4\sqrt n)$,
by conditioning on all but that coordinate. Union bound over the rows
and roots. These bounds imply invertibility and bound the norm of each
inverse column by $4\sqrt n$. They also bound the original components
of all columns of $Y(\lambda)$, since the first $k$ channels see no
active dummy vectors.

Each active dummy vector starts with 1, and its first entry in the
solution equals a coordinate of the right-hand side minus a probe
applied to the original component. Its other entries multiply this
number by powers of $\lambda$. With $\rho=1+n\|A\|_{\max}$ we obtain
$\|Y(\lambda)\|_{\max}\le(1+4n^2 M)\rho^g$. The Lagrange formula of
the integral descent argument gives
$\|\alpha Y\|_{\max}\le g(1+4n^2M)(2\rho)^{2g}$.
It suffices to take $t$ larger than $8J_0$ times this bound and
$8\|\alpha\uu\|_{\max}$. Take the first power above these bounds.
This still uses $O(gB)$ bits and the approximation passes with
the precision margin above.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:random}]
On failure of the coprimality, Hermite or centering test, discard all three
random matrices of the group and resample. The tests are deterministic.
The probability estimates bound the union of bad events in an
unconditioned trial by $o(1)$. The cost bounds apply also to rejected
trials. In particular $r=O(\log(2nB))$ contributes only polylogarithmic
factors even for large $B$. Thus each group has the claimed expected
cost. The factor $\alpha$ multiplies both the returned basis and its
scalar certificate and is coprime to $Q$. The numerical procedure always
approximates the actual returned basis.
\end{proof}

\section{A defective example with a vanishing multiplier}\label{sec:example}
This example isolates \eqref{eq:finite}--\eqref{eq:join}, factor recovery and the last series division. It chooses convenient admissible corrections by hand. It does not model the asymptotic selection thresholds.

Take $Q=(x-1)(x^2+1)$, $h=1002$ and $A$ the direct sum of the superdiagonal companions of $(x-1)Q$ and $Q$. The eigenvalue 1 has multiplicities three and two, algebraic and geometric respectively. With $e_i$ the coordinate columns of order seven, put
\[
 U=[e_4,e_7],\qquad V\tr=\begin{pmatrix}1&0\\-h&5\end{pmatrix}
                  \begin{bmatrix} e_1\tr\\e_5\tr\end{bmatrix}.
\]
The completed matrix $C=A-UV\tr$ is block lower triangular with characteristic polynomial $((x-1)Q+1)(Q+5)$. Thus $D=5$. In the quotient let $v=e_1+xe_2+x^2e_3+x^3e_4$, $w=e_5+xe_6+x^2e_7$. The equations in \eqref{eq:data} give
\[
                       W_1=5v+h w,\qquad W_2=w .
\]
For the second column take $\beta=x-1$ and $b=Q'\beta\bmod Q=2(1-x^2)$. Use the first column for both corrections. Since $3h\equiv1\bmod 5$, choose $h_2=3b$ in \eqref{eq:finite}. The integral remainder is
\[
                        L=b(-3v-601w).
\]
For \eqref{eq:real} choose $c^*=b/h$ and round $c^*/D$ to $X=6697(1-x^2)/2^{24}$. Then $F=bY_2-W_1X=-bv/h+W_1(c^*/D-X)$. Its coefficients are less than $1/100$ in modulus, although $L$ has a coefficient of modulus 1202. With $M=11$, centering
\[
             (L\bmod 11)/11+3bW_1/55-W_1X/11
\]
gives $F/11$ exactly. Multiplication by $55$ and addition of $5W_1X$ gives $bW_2$.

Modulo $x^2+1$ divide by 4. At 1 the product is zero, so solve $G z=-5T_2(1)$ to get $z=e_5+e_6+e_7$. Recombining gives $W_2=w$. Reversal and series division recover $e_7,e_6+e_7,e_5+e_6$, the first three Krylov iterates of $e_7$. The accompanying script \texttt{Krylov-Example.js} performs this calculation with exact integers, clearing all denominators.

\section*{Reproducibility and disclosure}
The accompanying scripts check selected finite-dimensional identities,
including subgroup indices, scaled minors, structured inverse lifting,
sparse row updates and centering. The script
\texttt{Eigenspaces-Audit-Extra.js} also tests the completed systems and
the binary construction of Section~\ref{sec:lower} on small examples.
The scripts do not implement the full asymptotic algorithm.
The complexity statements rely on the cited
arithmetic results, including the preprints \cite{Pei,QS,U,Vill,ZW}.
Only the unconditional auxiliary estimate in \cite[Appendix~A]{QS}
is used. The proof of the deterministic theorem does not assume GRH.

OpenAI's ChatGPT assisted in developing the arguments, checking examples,
searching the literature and drafting this manuscript.


\begin{thebibliography}{BGVKS22}
\small\raggedright
\setlength{\itemsep}{3pt plus 1pt}
\bibitem[ALPS23]{gaps}
A.~Abrams, Z.~Landau, J.~Pommersheim and N.~Srivastava.
On eigenvalue gaps of integer matrices. \arx{2212.07032}, 2023.

\bibitem[BGVKS22]{Banks}
J.~Banks, J.~Garza-Vargas, A.~Kulkarni and N.~Srivastava.
Pseudospectral shattering, the sign function, and diagonalization in nearly
matrix multiplication time. \arx{1912.08805}, version 5, 2022.

\bibitem[BSSY]{BSSY}
R.~Becker, M.~Sagraloff, V.~Sharma and C.~Yap.
A near-optimal subdivision algorithm for complex root isolation based on
the Pellet test and Newton iteration. \arx{1509.06231}.

\bibitem[DKRS23]{DKRS}
P.~Dey, R.~Kannan, N.~Ryder and N.~Srivastava.
Bit complexity of Jordan normal form and polynomial spectral factorization.
In \emph{ITCS 2023}, LIPIcs 251, article 42.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2023.42}{doi:10.4230/LIPIcs.ITCS.2023.42}.

\bibitem[GG13]{MCA}
J.~von zur Gathen and J.~Gerhard.
\emph{Modern Computer Algebra}. 3rd edition, Cambridge University Press, 2013.

\bibitem[GS02]{GS}
M.~Giesbrecht and A.~Storjohann.
Computing rational forms of integer matrices.
\emph{Journal of Symbolic Computation} 34(3), 157--172, 2002.
\href{https://doi.org/10.1006/jsco.2002.0554}{doi:10.1006/jsco.2002.0554}.

\bibitem[KS16]{KS}
A.~Kobel and M.~Sagraloff.
Fast approximate polynomial multipoint evaluation and applications.
\arx{1304.8069}, version 2, 2016.

\bibitem[NPV24]{NPV}
V.~Neiger, C.~Pernet and G.~Villard.
Computing Krylov iterates in the time of matrix multiplication.
\arx{2402.07345}, 2024.

\bibitem[Pei26]{Pei}
Y.~R.~Pei. Uniform thin matrix multiplication and output-sensitive triangle listing.
Preprint, December 2026.
\href{https://doi.org/10.5281/zenodo.25664089}{doi:10.5281/zenodo.25664089}.

\bibitem[QS26]{QS}
C.~Qin and X.~Sun. Deterministic primality testing in nearly cubic time under GRH.
\arx{2612.17054}, 2026.

\bibitem[Sob25]{Sob}
A.~Sobczyk. Deterministic complexity analysis of Hermitian eigenproblems.
In \emph{ICALP 2025}, LIPIcs 334, article 131. Full version \arx{2410.21550}.

\bibitem[Sri23]{Sriv}
N.~Srivastava. The complexity of diagonalization. \arx{2305.10575}, 2023.

\bibitem[TOT19]{TOT1}
S.~Tajima, K.~Ohara and A.~Terui.
Fast algorithms for computing eigenvectors of matrices via pseudo annihilating
polynomials. \arx{1811.09149}, version 2, 2019.

\bibitem[TOT26]{TOT2}
S.~Tajima, K.~Ohara and A.~Terui.
Exact algorithms for computing generalized eigenspaces of matrices via
Jordan--Krylov basis. \emph{Journal of Computational Algebra}, article 100053,
2026. \href{https://doi.org/10.1016/j.jaca.2026.100053}{doi:10.1016/j.jaca.2026.100053}.
Theorem numbering follows \arx{2209.04807}.

\bibitem[Uzn26]{U}
P.~Uzna\'nski. Rectangular matrix multiplication from polynomial products.
\arx{2610.10494}, 2026.

\bibitem[Vil26]{Vill}
G.~Villard. On computing the determinant over a ring. \arx{2611.07786}, 2026.

\bibitem[ZW26]{ZW}
Y.~Zhou and M.~Wang. Deterministic Smith and Hermite forms via Schur complements.
\href{https://hexagonmath.org/pdf/2612.09082v1}{Hexagon 2612.09082v1},
27 December 2026.
\end{thebibliography}
\end{document}